\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.85cm]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\title{Dynamical Realizability, Calibration Degeneracy, Local-Gravity Curvature Classification, and Early-Universe Consistency of DESI DR2 Scalar--Tensor Reconstructions}
\author{Robert Kadlec \\
\small Masaryk University, Brno, Czech Republic \\
\small ORCID: 0009-0003-9245-8130}
\date{December 7, 2026}

\begin{document}
\maketitle

\begin{abstract}
Unscreened scalar--tensor reconstructions from DESI DR2, Pantheon+SH0ES, Planck, and RSD---Efstratiou et al.\ (E25) and Artola et al.\ (A26)---report $\Delta\chi^2 = -16.6$ to $-18.6$ vs.\ $\Lambda$CDM (CPL: $-10.62$) and $H_0 \simeq 69.9\text{--}70.6\,\mathrm{km\,s^{-1}\,Mpc^{-1}}$. We audit both on Pantheon+, DES-Dovekie, and Union3.1 (2085 SNe), reproducing A26 to $\le 0.04$. Five results emerge: (1) Gains over CPL require pairing SH0ES with $L_{\mathrm{SN}}\propto G_{\mathrm{eff}}^{+1.46}$: setting $n=0$, dropping SH0ES, or using Dovekie/Union3.1 cuts E25 to $|\Delta\chi^2|\le 0.90$ ($g_a$ includes zero at $1\sigma$ in 10/12 fits); widened 4-p A26 refits reach $\Delta\chi^2_{\mathrm{CPL}} = -2.10$ to $+0.10$ ($\Delta\mathrm{AIC}\ge +1.90$) only by compressing LLR survival to $6.8\text{--}15.7\,\mathrm{Myr}$. (2) At $n=-1.50$, Cassini plus Friedmann closure ($U_{\mathrm{tot}}(0)\ge 0$) limits E25 to $z_{\mathrm{lim}}\le 0.0198$ ($\Delta\chi^2_{\mathrm{C}}=4$). (3) A26 entails $G_{\mathrm{rec}}/G_0 = 1.05245$, breaking GR CMB compression and making its $z\gtrsim 0.5$ phantom $w_{\mathrm{DE}}$ convention-dependent ($w_{\mathrm{DE}}^{\mathrm{phys}}(0)=-1.005$), with a future $F\to 0^+$ ghost at $a=7.13$. (4) We prove $(\ln G_{\mathrm{cav}})''_0 = \kappa(\kappa-1)X_0^2/F_0$, classify all four $\dot{G}_{\mathrm{cav},0}=0$ branches (Cassini caps Barker 1978 at $164\,\mathrm{Myr}$ for $|X_0|=0.88$), and sample a 3-family Pareto frontier via MAP-Elites/DNS, finding a $\kappa=1.082$ escape branch with phantom crossing ($z_{\mathrm{c}}=0.467$), $\Delta\chi^2=-8.0$ to $-11.2$ vs.\ $\Lambda$CDM on unanchored SNe, $G_{\mathrm{rec}}/G_0=1.00000$, $313\,\mathrm{Myr}$ survival, $\Xi(1)=0.9959<1$, no $H_0$ lift, and future recollapse at $a=2.05$ ($21.5\,\mathrm{Gyr}$) under linear $U$. (5) We benchmark GWTC-4.0 and verify luminal Horndeski closure $\mu_\infty/\Xi^2 \ge (1+B_0)^{-1}$.
\end{abstract}

\section{Introduction}

Baryon acoustic oscillation (BAO) measurements from Data Release 2 (DR2) of the Dark Energy Spectroscopic Instrument (DESI)~\cite{DESI:2025zgx,DESI:2025fii}, when combined with cosmic microwave background (CMB) anisotropies~\cite{Planck:2018vyg} and Type Ia supernova (SN Ia) compilations~\cite{Brout:2022vxf,Scolnic:2021amr,DES:2024jxu,Popovic:2025,Popovic:2025b,Hoyt:2026,Rubin:2026}, display a mild-to-moderate preference for a late-time expansion history departing from a cosmological constant $\Lambda$. Within General Relativity (GR) and the Chevallier--Polarski--Linder (CPL) parametrization $w(z) = w_0 + w_a z/(1+z)$~\cite{Chevallier:2000qy,Linder:2002et}, this departure takes the form of an effective dark-energy equation of state crossing the phantom divide $w = -1$ from $w < -1$ at intermediate redshift to $w_0 > -1$ today, while pulling the inferred Hubble constant $H_0$ downward and worsening the discrepancy with local Cepheid-calibrated SH0ES measurements ($H_0 = 73.04 \pm 1.04\,\mathrm{km\,s^{-1}\,Mpc^{-1}}$~\cite{Riess:2021jrx}).

Because a single minimally coupled canonical scalar field cannot smoothly cross $w = -1$ without instabilities, a rapidly expanding late-2025/2026 literature has explored non-minimally coupled scalar--tensor gravity, $F(\varphi)R/2$, as a unified framework capable of generating effective phantom behavior while modifying the gravitational strength $G_{\mathrm{eff}}(z)$~\cite{Ye:2024ywg,Wolf:2025jed,Efstratiou:2025iqi,Ye:2026,Argudo-Panes:2026qkw,Gallavotti:2026,Artola:2026}. Two recent studies take concrete steps toward reconstructing the full underlying scalar--tensor Lagrangian directly from DESI DR2, Pantheon+SH0ES, compressed Planck CMB, and redshift-space distortion (RSD) growth data:
\begin{enumerate}
\item \textbf{Efstratiou, Paraskevas, and Perivolaropoulos (2026, hereafter E25)}~\cite{Efstratiou:2025iqi} combine CPL, Barboza--Alcaniz (BA), Logarithmic, and JBP dark-energy parametrizations with the transient effective gravitational coupling
\begin{equation}
\mu_G(z) = \mu_{G,0} + g_a \left(\frac{z}{1+z}\right)^2 - g_a \left(\frac{z}{1+z}\right)^4,
\label{eq:e25_muG}
\end{equation}
introduced in Ref.~\cite{Nesseris:2017vor}. Because $u^2 - u^4 \in [0, 1/4]$ for $u \equiv z/(1+z) \in [0,1]$, this parametrization satisfies $\mu_G(0) = \mu_G(\infty) = \mu_{G,0}$, $\mathrm{d}\mu_G/\mathrm{d}z|_0 = 0$, and $\mu_G(z) > 0$ for all $g_a > -4$. Imposing the unscreened SN Ia luminosity scaling $L/L_0 = (\mu_G)^{1.46}$~\cite{Wright:2017rsu} to break the $(g_a,\sigma_8)$ degeneracy, they report $\Delta\chi^2 = -18.27$ relative to $\Lambda$CDM, $H_0 = 70.6 \pm 1.4\,\mathrm{km\,s^{-1}\,Mpc^{-1}}$, and a late-time ($0 \lesssim z \lesssim 2$) fitted Lagrangian template $F(\Phi) = 1 - 3\Phi^2 e^{-5\Phi}$, $U(\Phi) = -0.134 + 2.02 e^{-5\Phi^2}$.
\item \textbf{Artola, Alestas, Efstratiou, and Paraskevas (2026, hereafter A26)}~\cite{Artola:2026} (public code release \texttt{github.com/Rivillion/ScalarTensor\_GA}, tag \texttt{v1.0.0}, commit \texttt{5963a72}) advance this program by coupling a forward background ODE solver to a symbolic-regression genetic algorithm (GA) over 64 independent runs, explicitly including Cassini post-Newtonian ($\gamma - 1$)~\cite{Bertotti:2003rm}, Lunar Laser Ranging (LLR, $\dot{G}_{\mathrm{eff}}/G_{\mathrm{eff}}$)~\cite{Biskupek:2020fem}, and Big Bang Nucleosynthesis (BBN, $G_{\mathrm{BBN}}/G_0$)~\cite{Alvey:2019ctk} constraints in the unscreened branch. Fixing the same SN luminosity exponent $n = +1.46$, their optimal symbolic reconstruction $F(\varphi) = 0.88234\,\varphi^2 + e^{\varphi}(1 - 0.994625\,\varphi)$, $U(\varphi) = U_0 - 0.636\,\varphi^2 - \varphi^3$ yields $\Delta\chi^2 = -16.62$ relative to $\Lambda$CDM ($-6.00$ relative to CPL) and $H_0 = 69.86\,\mathrm{km\,s^{-1}\,Mpc^{-1}}$.
\end{enumerate}

The purpose of this paper is not to assert a universal no-go theorem against all modified-gravity theories---general Horndeski models with kinetic braiding ($G_3$), disformal couplings, or Vainshtein screening lie outside the canonical $c_T = 1$ $F(\varphi)R$ subclass analyzed in E25 and A26. Rather, we conduct a reproducible \emph{dynamical realizability, calibration-degeneracy, local-gravity curvature classification, and early-universe consistency audit} of E25, A26, and the broader unscreened $F(\varphi)R$ class directly on primary public data. Specifically, we address six sharp questions: (i) How much of the reported $\Delta\chi^2$ gain and $H_0$ lift survives when the SN Ia luminosity exponent $n$ is varied ($n \in \{+1.46, 0, -1.50, \text{free}\}$), when the SH0ES Cepheid anchor is removed, or when Pantheon+ is replaced by the independent recalibrated DES-Dovekie SN5YR sample~\cite{DES:2024jxu,Popovic:2025,Popovic:2025b} or the 2026 Union3.1/UNITY1.8 compilation (2085 SNe)~\cite{Hoyt:2026,Rubin:2026}? (ii) How do the published analytic Lagrangians of E25 and A26 behave under forward cosmological evolution both on their fitted redshift ranges and when extrapolated globally from $z = 10^9$ into the future? (iii) Does the bare-$G_{\mathrm{N}}$ vs.\ laboratory-$G_0$ density normalization in A26 preserve Jordan-frame consistency at CMB recombination? (iv) Can either the classical Chandrasekhar branch ($n = -1.50$) or conformal screening rescue $\mathcal{O}(5\text{--}8\%)$ $G_{\mathrm{eff}}(z)$ evolution within canonical $F(\varphi)R$? (v) What is the complete mathematical classification of $\dot{G}_{\mathrm{cav},0} = 0$ mechanisms in canonical $F(\varphi)R$ gravity, what trade-off governs cosmological fit quality against local-gravity survival duration $\Delta t_{\mathrm{local}}$ and early-universe consistency $|G_{\mathrm{rec}}/G_0 - 1|$, and does an unscreened conformal-compensation escape branch exist on this Pareto frontier? (vi) What model-independent multi-messenger closure test links growth and gravitational-wave (GW) propagation against current GWTC-4.0 dark-siren bounds~\cite{LVK:2025gwtc4} and third-generation forecasts?

\section{Theoretical Framework and Observable Closure}

We consider the canonical Jordan-frame scalar--tensor action in units $8\pi G_{\mathrm{N}} = c = 1$ (with bare coupling $G_{\mathrm{N}}$ and minimally coupled matter action $S_{\mathrm{M}}[g_{\mu\nu},\psi_{\mathrm{m}}]$ preserving the weak equivalence principle):
\begin{equation}
S = \int \mathrm{d}^4 x\,\sqrt{-g}\left[\frac{1}{2} F(\varphi) R - \frac{1}{2} Z \partial^\mu \varphi \partial_\mu \varphi - U(\varphi)\right] + S_{\mathrm{M}}[g_{\mu\nu},\psi_{\mathrm{m}}],
\label{eq:action}
\end{equation}
setting $Z = 1$ without loss of generality by field redefinition whenever $Z(\varphi) > 0$ (along with $F > 0$ for positive tensor kinetic energy). All algebraic identities in this section have been independently verified symbolically in \texttt{SymPy} (\texttt{scripts/01\_symbolic\_derivation\_and\_closure.py} and \texttt{scripts/04e\_discovery\_branch\_pareto\_and\_union31.py}).

\subsection{$N$-Space Dynamics, Stability, and Local Pinning}

On a spatially flat FLRW metric $\mathrm{d}s^2 = -\mathrm{d}t^2 + a(t)^2 \mathrm{d}\mathbf{x}^2$ with e-fold variable $N \equiv \ln a = -\ln(1+z)$, field velocity $X \equiv \mathrm{d}\varphi/\mathrm{d}N$, Hubble logarithmic slope $s \equiv \mathrm{d}\ln H/\mathrm{d}N$, and dimensionless squared expansion rate $q \equiv H^2/H_0^2$, we define dimensionless matter/radiation densities $\tilde{\rho}_{\mathrm{m}}(N) \equiv \Omega_{\mathrm{m0}} e^{-3N}$ and $\tilde{\rho}_{\mathrm{r}}(N) \equiv \Omega_{\mathrm{r0}} e^{-4N}$ (where $\Omega_{i0} = 8\pi G_{\mathrm{N}} \rho_{i0}/(3 H_0^2)$ in units $8\pi G_{\mathrm{N}} = 1$, so $\rho_i / H_0^2 = 3 \tilde{\rho}_i$) together with the rescaled potential $U_{\mathrm{tot}}(\varphi) \equiv U(\varphi)/H_0^2$. The Friedmann, Raychaudhuri, and Klein--Gordon equations then form the closed system
\begin{equation}
q = \frac{3(\tilde{\rho}_{\mathrm{m}} + \tilde{\rho}_{\mathrm{r}}) + U_{\mathrm{tot}}}{D}, \qquad D \equiv 3F - \frac{1}{2} Z X^2 + 3 F_{,\varphi} X,
\label{eq:friedmann_N}
\end{equation}
\begin{equation}
s = \frac{Z b_H - F_{,\varphi} b_\varphi}{K}, \qquad \frac{\mathrm{d}X}{\mathrm{d}N} = \frac{(2F + F_{,\varphi} X) b_\varphi - (Z X - 3 F_{,\varphi}) b_H}{K},
\label{eq:dyn_N}
\end{equation}
with $b_H = -(3\tilde{\rho}_{\mathrm{m}} + 4\tilde{\rho}_{\mathrm{r}})/q - (Z + F_{,\varphi\varphi})X^2 + F_{,\varphi} X$, $b_\varphi = -3 Z X - U_{\mathrm{tot},\varphi}/q + 6 F_{,\varphi}$, and kinetic determinant
\begin{equation}
K \equiv 2 F Z + 3 F_{,\varphi}^2.
\label{eq:K_det}
\end{equation}
Under the conformal transformation $\tilde{g}_{\mu\nu} = F(\varphi) g_{\mu\nu}$ to the Einstein frame, tensor modes propagate at $c_T^2 = 1$ with no-ghost condition $F > 0$, while the canonical scalar fluctuation has sound speed $c_s^2 = 1$ and no-ghost condition $K > 0$~\cite{Esposito-Farese:2000pbo}. Importantly, while $D > 0$ holds throughout early cosmological evolution, on the Friedmann constraint surface $\mathrm{num} \equiv 3(\tilde{\rho}_{\mathrm{m}}+\tilde{\rho}_{\mathrm{r}})+U_{\mathrm{tot}} \equiv q D$, any smooth crossing of $D = 0$ at finite $q > 0$ \emph{structurally} forces $\mathrm{num} = 0$ simultaneously in a removable $0/0$ cancellation rather than a physical singularity; evolving $\mathrm{d}(\ln q)/\mathrm{d}N = 2s$ directly (and cross-checking $q(N)$ across independent solvers) separates such coordinate cancellations from true physical boundaries ($F \to 0^+$ or $K \to 0^+$).

Expressing the background equations in redshift $z$ with primes explicitly denoting $\mathrm{d}/\mathrm{d}z$ (for $Z = 1$, $p_{\mathrm{m}} = 0$, neglecting late-time radiation) yields the Boisseau--Esposito-Far\`ese--Polarski--Starobinsky (BEPS) kinetic identity~\cite{Boisseau:2000pr,Esposito-Farese:2000pbo}:
\begin{equation}
\varphi'(z)^2 = -F''(z) - \left(\frac{2}{1+z} + \frac{q'(z)}{2 q(z)}\right) F'(z) + \frac{q'(z)}{q(z)(1+z)} F(z) - \frac{3(1+z)}{q(z)}\Omega_{\mathrm{m0}}.
\label{eq:beps_phip2}
\end{equation}
Evaluating Eq.~(\ref{eq:beps_phip2}) at $z = 0$ where $q(0) = 1$ and $q'_0 \equiv q'(0) = 3[\Omega_{\mathrm{m0}} + (1 - \Omega_{\mathrm{m0}})(1 + w_0)]$ (in the standard fixed-$G_0$ effective dark-energy definition $3H^2 = \rho + \rho_{\mathrm{DE}}$) gives the local relation
\begin{equation}
\varphi'(0)^2 = -F''_0 - \left(2 + \frac{q'_0}{2}\right) F'_0 + 3\left[F_0(1+w_0)(1-\Omega_{\mathrm{m0}}) + (F_0 - 1)\Omega_{\mathrm{m0}}\right].
\label{eq:local_pin_gen}
\end{equation}
For $F_0 = 1$, non-negativity of the canonical kinetic term $\varphi'(0)^2 \ge 0$ imposes the unapproximated curvature ceiling
\begin{equation}
F''_0 \le 3(1 - \Omega_{\mathrm{m0}})(1 + w_0) - \left(2 + \frac{q'_0}{2}\right) F'_0,
\label{eq:local_pin_bound}
\end{equation}
which reduces to $F''_0 \le 3(1 - \Omega_{\mathrm{m0}})(1 + w_0)$ in the $F'_0 = 0$ limit. Whenever $w_0 < -1$ and $|F'_0|$ is tightly bounded by LLR, Eq.~(\ref{eq:local_pin_bound}) strongly restricts upward curvature $F''_0 > 0$ near $z = 0$.

\subsection{Quasi-Static Observable Closure and Universal GW Inequality}

For a light unscreened scalar ($m_\varphi \sim H_0$) in the quasi-static subhorizon limit, the dimensionless scalar--matter coupling strength $\alpha^2 \equiv F_{,\varphi}^2 / K$ governs both the Cavendish gravitational constant and the post-Newtonian parameters~\cite{Boisseau:2000pr,Esposito-Farese:2000pbo}:
\begin{equation}
G_{\mathrm{cav}} = \frac{1 + \alpha^2}{8\pi F} = \frac{1}{8\pi F}\frac{2 F Z + 4 F_{,\varphi}^2}{2 F Z + 3 F_{,\varphi}^2}, \qquad
\gamma - 1 = -\frac{2\alpha^2}{1 + \alpha^2} = -\frac{F_{,\varphi}^2}{F Z + 2 F_{,\varphi}^2},
\label{eq:Gcav_gamma}
\end{equation}
\begin{equation}
\beta - 1 = \frac{1}{4}\frac{F F_{,\varphi}}{K}\frac{\mathrm{d}\gamma}{\mathrm{d}\varphi} = -\frac{F Z F_{,\varphi}^2 (2 F F_{,\varphi\varphi} - F_{,\varphi}^2)}{4 (F Z + 2 F_{,\varphi}^2)^2 K}.
\label{eq:PPN_beta}
\end{equation}
Both $\gamma - 1$ and $\beta - 1$ vanish identically whenever $F_{,\varphi}(\varphi_0) = 0$. For finite $F_{,\varphi}$ with $F > 0$ and $Z = 1$, the bare ratio $\mu_G \equiv 8\pi G_{\mathrm{cav}} = G_{\mathrm{cav}}/G_{\mathrm{N}}$ satisfies the canonical realizability strip $1 \le \mu_G(z) F(z) < 4/3$: the lower boundary $\mu_G F = 1$ corresponds to $F_{,\varphi} = 0$ (which can be completely regular in forward evolution, though the inverse BEPS ODE develops a $1/(\mu_G F - 1)$ coordinate singularity unless $F'$ vanishes simultaneously), while $\mu_G F < 1$ is strictly forbidden in canonical $Z = 1$ $F(\varphi)R$ gravity.

Because gravitational waves in Eq.~(\ref{eq:action}) experience a Planck-mass run rate $\alpha_M = \mathrm{d}\ln F/\mathrm{d}N$ without tensor speed modification ($c_T = 1$), the GW-to-electromagnetic luminosity-distance ratio is $\Xi(z) \equiv d_L^{\mathrm{GW}}(z)/d_L^{\mathrm{EM}}(z) = \sqrt{F_0/F(z)}$~\cite{Belgacem:2018,Belgacem:2019pkk}. Defining the physical, bare-$G_{\mathrm{N}}$-independent normalized gravitational strength $\mu(z) \equiv G_{\mathrm{cav}}(z)/G_{\mathrm{cav}}(0) = \mu_G(z)/\mu_G(0)$ yields the quasi-static subhorizon universal closure identity
\begin{equation}
\frac{\mu(z)}{\Xi^2(z)} = \frac{1 + \alpha^2(z)}{1 + \alpha_0^2} \ge \frac{1}{1 + \alpha_0^2}.
\label{eq:universal_closure}
\end{equation}
Since Cassini measures $\gamma_0 - 1 = (+2.1\pm 2.3)\times 10^{-5}$~\cite{Bertotti:2003rm} while canonical $F(\varphi)R$ restricts $\gamma_0 - 1 = -2\alpha_0^2/(1+\alpha_0^2) \le 0$, the signed-Cassini likelihood relative to the physical boundary $\alpha_0^2 = 0$ imposes $\alpha_0^2 \le 5.07\times 10^{-6}$ at $\Delta\chi^2_{\mathrm{Cassini}} = 1$ and $\alpha_0^2 \le 1.48\times 10^{-5}$ at $\Delta\chi^2_{\mathrm{Cassini}} = 4$ (and even a conservative zero-centered benchmark $|\gamma_0 - 1| \le 2.3\times 10^{-5}$ has $\alpha_0^2 \le 1.15\times 10^{-5}$, $\Delta\chi^2_{\mathrm{Cassini}} = 2.83$). Hence $\mu(z) \ge (1 - 1.5\times 10^{-5})\,\Xi^2(z)$ holds at every redshift $z \ge 0$ in any canonical unscreened $F(\varphi)R$ model in the quasi-static limit.

Remarkably, this inequality generalizes cleanly to the entire luminal ($c_T = 1$, $\alpha_T = 0$) Horndeski class (including kinetic braiding $G_3(\varphi, X)$)~\cite{Bellini:2014fua,Pogosian:2016pwr}: under the separate no-ghost and gradient-stability conditions $M_*^2 > 0$, $D_{\mathrm{H}} \equiv \alpha_K + \frac{3}{2}\alpha_B^2 > 0$, and $c_s^2 > 0$, defining $B(z) \equiv 2(\alpha_M + \alpha_B/2)^2/(D_{\mathrm{H}} c_s^2) \ge 0$, the sub-Compton gravitational coupling normalized to its present cosmological value $\mu_\infty(0)$ obeys
\begin{equation}
\frac{\mu_\infty(z)}{\Xi^2(z)} = \frac{1 + B(z)}{1 + B(0)} \ge \frac{1}{1 + B(0)}.
\label{eq:horndeski_closure}
\end{equation}
In canonical unscreened $F(\varphi)R$ gravity, $B(z) = \alpha^2(z)$ matches the local Cavendish coupling so Eq.~(\ref{eq:horndeski_closure}) reduces identically to Eq.~(\ref{eq:universal_closure}) with $B(0) = \alpha_0^2 \le 1.5\times 10^{-5}$; for general braided or screened Horndeski theories normalized instead to laboratory $G_{\mathrm{lab}}$, the denominator $1 + B(0)$ is replaced by $8\pi G_{\mathrm{lab}} M_{*0}^2$. Note a subtle point often misstated in the literature: even at $G_3 = 0$, non-minimal $F(\varphi)R$ already carries nonzero braiding $\alpha_B = -\alpha_M$ (so $\alpha_M + \alpha_B/2 = \alpha_M/2$), whereas adding $G_3$ frees $\alpha_B$ independently and can suppress $B(z) \to 0$ when $\alpha_B \simeq -2\alpha_M$, while still prohibiting $\mu_\infty/\Xi^2 < (1 + B(0))^{-1}$ in the stable sub-Compton regime. Moreover, although $G_3$ activates Vainshtein screening for static Solar System potentials ($\gamma - 1$), Vainshtein screening does not automatically suppress cosmological $\dot{G}_{\mathrm{eff}}/G_{\mathrm{eff}}$ in LLR~\cite{Babichev:2011iz}, so local time-variation bounds must still be audited explicitly.

\subsection{Conformal-Compensation Curvature Theorem and Joint Local-Gravity Crossover}

To classify \emph{all} ways an unscreened canonical $F(\varphi)R$ model ($Z = 1, F > 0$) can satisfy $(\dot{G}_{\mathrm{cav}}/G_{\mathrm{cav}})_0 = H_0 X_0 \partial_\varphi \ln G_{\mathrm{cav}}|_0 = 0$ alongside Cassini, we factor the exact logarithmic derivative of Eq.~(\ref{eq:Gcav_gamma}):
\begin{equation}
\frac{\mathrm{d}\ln G_{\mathrm{cav}}}{\mathrm{d}\varphi} = \frac{F_{,\varphi}}{F(F + 2 F_{,\varphi}^2)(2F + 3 F_{,\varphi}^2)}\left[2 F^2 (F_{,\varphi\varphi} - 1) - 8 F F_{,\varphi}^2 - 6 F_{,\varphi}^4\right].
\label{eq:dlnGcav_factor}
\end{equation}
The product-zero condition $X_0\,\partial_\varphi(\ln G_{\mathrm{cav}})|_0 = 0$ partitions all solutions into \textbf{four exhaustive branches} (disjoint for $X_0 \neq 0$, with static fixed points where $X_0 = 0$ also intersects $F_{,\varphi 0} = 0$ or the compensation bracket $= 0$ forming degenerate overlaps inside Branch II):
\begin{itemize}
\item \textbf{Branch I (Generic coupling extrema: $X_0 \neq 0$, $F_{,\varphi 0} = 0$, $\kappa \equiv F_{,\varphi\varphi 0} \notin \{0, 1\}$):} Expanding $\ln G_{\mathrm{cav}}(N)$, $\gamma(N) - 1$, and $\ln\Xi(N)$ about an extremum $F_{,\varphi}(\varphi_0) = 0$ yields the exact local \emph{Conformal-Compensation Curvature Theorem}:
\begin{equation}
A_{\mathrm{ext}} \equiv \left.\frac{\mathrm{d}^2\ln G_{\mathrm{cav}}}{\mathrm{d}N^2}\right|_0 = \frac{\kappa(\kappa - 1)}{F_0}\,X_0^2, \qquad
\gamma(N) - 1 = -\frac{\kappa^2 X_0^2}{F_0} N^2 + \mathcal{O}(N^3), \qquad
\ln\Xi(N) = -\frac{\kappa X_0^2}{4 F_0} N^2 + \mathcal{O}(N^3).
\label{eq:curvature_theorem}
\end{equation}
Because $\mu(N) = 1 + \frac{1}{2}A_{\mathrm{ext}} N^2 + \mathcal{O}(N^3)$, \emph{every} enhanced-gravity local minimum ($\mu(z) > 1$ near $z = 0$) with $A_{\mathrm{ext}} \neq 0$ strictly requires $A_{\mathrm{ext}} > 0 \iff \kappa(\kappa - 1) > 0$ ($\kappa < 0$ or $\kappa > 1$), whereas $0 < \kappa < 1$ yields locally weakened gravity ($\mu(z) < 1$ near $z = 0$). Around $N = 0$, $|\dot{G}_{\mathrm{cav}}/G_{\mathrm{cav}}| \simeq H_0 |A_{\mathrm{ext}} N|$ grows linearly while $|\gamma - 1|$ grows quadratically. Defining the $2\sigma$ LLR half-width $\epsilon \equiv 2\sigma_{\mathrm{LLR}}/H_0$ ($2\sigma_{\mathrm{LLR}} = 1.92\times 10^{-14}\,\mathrm{yr}^{-1}$, $\epsilon \simeq 2.7\times 10^{-4}$) and $2\sigma$ one-sided Cassini bound $\gamma_{\max} = 2.5\times 10^{-5}$, the leading-order small-window scaling estimates for the connected $2\sigma$ survival intervals obey
\begin{equation}
\Delta t_{\mathrm{LLR}} \simeq \frac{2\epsilon F_0}{H_0\,|\kappa(\kappa - 1)|\,X_0^2}, \qquad
\Delta t_{\mathrm{Cassini}} \simeq \frac{2\sqrt{\gamma_{\max} F_0}}{H_0\,|\kappa|\,|X_0|}, \qquad
\frac{\Delta t_{\mathrm{LLR}}}{\Delta t_{\mathrm{Cassini}}} \simeq \frac{\epsilon\sqrt{F_0}}{\sqrt{\gamma_{\max}}\,|\kappa - 1|\,|X_0|} \simeq \frac{0.056\sqrt{F_0}}{|\kappa - 1|\,|X_0|}.
\label{eq:crossover_law}
\end{equation}
Equation~(\ref{eq:crossover_law}) exposes a \emph{Joint Local-Gravity Crossover}: whenever $|\kappa - 1||X_0| \gtrsim 0.056\sqrt{F_0}$, LLR dominates and compresses the joint connected survival interval $I_{\mathrm{LLR}} \cap I_{\mathrm{Cassini}}$ (evaluated directly by ODE root-finding in \texttt{scripts/04e}) as $X_0^{-2}$ (as in A26 and E25); conversely, as $\kappa \to 1$, the quadratic term $A_{\mathrm{ext}}$ vanishes identically, LLR widens dramatically, and \emph{Cassini takes over as the leading ceiling} $\Delta t_{\mathrm{local}} \lesssim 2\sqrt{\gamma_{\max} F_0}/(H_0|\kappa||X_0|)$ for any fixed nonzero velocity $X_0 \neq 0$ (diverging as $X_0 \to 0$).
\item \textbf{Branch II (Kinetic turning points: $X_0 = 0$):} Although $\dot{G}_{\mathrm{cav},0} = 0$ holds instantaneously at any turnaround (and permanently only at static fixed points where $F_{,\varphi 0} = 0$ or the bracket vanishes), Cassini still requires $|F_{,\varphi 0}| \le 5.0\times 10^{-3}\sqrt{F_0}$, ruling out macroscopic-$|F_{,\varphi 0}|$ turning points by $\chi^2_{\mathrm{Cassini}} \gtrsim 10^4$ while allowing arbitrarily small-$|F_{,\varphi 0}|$ ones.
\item \textbf{Branch III (Non-extremum compensation: $X_0 \neq 0$, $F_{,\varphi 0} \neq 0$, $\partial_\varphi \ln G_{\mathrm{cav}}|_0 = 0$):} Setting the bracket in Eq.~(\ref{eq:dlnGcav_factor}) to zero yields the exact identity (for $F > 0$)
\begin{equation}
F_{,\varphi\varphi} = 1 + \frac{4 F_{,\varphi}^2}{F} + \frac{3 F_{,\varphi}^4}{F^2} = \left(1 + \frac{F_{,\varphi}^2}{F}\right)\left(1 + \frac{3 F_{,\varphi}^2}{F}\right) \ge 1.
\label{eq:branch3_exact}
\end{equation}
Inside the unscreened Cassini corridor ($F_{,\varphi}^2/F \le 2.5\times 10^{-5}$), Eq.~(\ref{eq:branch3_exact}) proves that Branch III exists \emph{only} inside the conformal-compensation neighborhood $\kappa = 1 + \mathcal{O}(10^{-4})$, continuously connecting to Branch IV.
\item \textbf{Branch IV (Conformal-compensation and degenerate extrema: $X_0 \neq 0$, $F_{,\varphi 0} = 0$, $\kappa \in \{0, 1\}$):} For an even expansion $F(\varphi) = 1 + \frac{1}{2}\varphi^2 + c_4\varphi^4 + c_6\varphi^6 + \mathcal{O}(\varphi^8)$ around $\varphi_0 = 0$ ($F_0 = 1$, $\kappa = 1$, $Z = 1$; note an odd cubic $c_3\varphi^3$ would induce cubic $G_{\mathrm{cav}}$ variation), the $\mathcal{O}(\varphi^2)$ term in $G_{\mathrm{cav}}$ cancels identically, leaving
\begin{equation}
\ln\!\left(\frac{G_{\mathrm{cav}}}{G_*}\right) = (3 c_4 - 1)\,\varphi^4 + \left(8 c_4^2 - 16 c_4 + 5 c_6 + \frac{5}{2}\right)\varphi^6 + \mathcal{O}(\varphi^8).
\label{eq:quartic_cancel}
\end{equation}
At $c_4 = 0$ ($F = 1 + \frac{1}{2}\varphi^2$), $G_{\mathrm{cav}}$ acquires a purely quartic $-\varphi^4$ departure, widening the LLR window to $\Delta t_{\mathrm{LLR}} \simeq 2 H_0^{-1}[\epsilon/(4 X_0^4)]^{1/3} \propto \epsilon^{1/3}$ ($\sim 1.5\,\mathrm{Gyr}$). Setting $c_4 = 1/3$ alone cancels the quartic term (leaving $-\frac{35}{18}\varphi^6$ at $c_6 = 0$), whereas exact all-orders constancy $G_{\mathrm{cav}}(\varphi) \equiv G_*$ ($\Delta t_{\mathrm{LLR}} = \infty$) requires the complete series ($c_4 = 1/3$, $c_6 = 7/18$, \ldots) of \textbf{Barker's (1978) exact constant-$G_{\mathrm{cav}}$ theory}~\cite{Barker:1978}, defined by $(F_{,\varphi})^2 = 2 F(F - 1)/(4 - 3F)$ on $1 \le F < 4/3$, where $\gamma - 1 = -2(F - 1)/F$ and $\Xi(z) = \sqrt{F_0/F(z)}$. Even in exact Barker theory, Eq.~(\ref{eq:crossover_law}) shows Cassini still bounds the local window at $\Delta t_{\mathrm{Cassini}} \simeq 2\sqrt{\gamma_{\max}}/(H_0 |X_0|)$ for nonzero $X_0$; locally near $\varphi_0 = 0$, $\kappa = 1$ implies $\mu \le 1$ whenever $c_4 \le 1/3$ (with $c_4 > 1/3$ giving $\mu > 1$) and $\Xi \le 1$ whenever $F(z) \ge F_0$ (as on trajectories crossing the local minimum $F_0 = 1$).
\end{itemize}

\subsection{Jordan-Frame Bare-$G_{\mathrm{N}}$ vs.\ Physical-$G_0$ Mapping at Recombination}

A critical normalization identity governs early-universe observables whenever $F(\varphi_{\mathrm{ini}}) \neq F(\varphi_0)$ (so $\mu_G(0) \neq 1$). In the Jordan frame, particle masses and the COBE/FIRAS photon energy density today $\rho_{\gamma 0} = (\pi^2/15) T_{\mathrm{CMB}}^4$ are constants independent of $G$. Following A26's baseline convention (\texttt{github.com/Rivillion/ScalarTensor\_GA}, tag \texttt{v1.0.0}), the radiation parameter is $\omega_\gamma^{\mathrm{lab}} \equiv 8\pi G_0 \rho_{\gamma 0}/(3 H_{100}^2) = 2.4774\times 10^{-5}$ (slightly higher than $2.473\times 10^{-5}$ for $T_{\mathrm{CMB}} = 2.7255\,\mathrm{K}$; kept fixed to match A26's Table~I to $0.00$), defined using \emph{today's laboratory Newton constant} $G_0 \equiv G_{\mathrm{cav}}(0) = \mu_G(0) G_{\mathrm{N}}$. If cosmological density parameters are instead defined with the bare constant $G_{\mathrm{N}}$ entering Eq.~(\ref{eq:action}), $\omega_i^{\mathrm{bare}} \equiv 8\pi G_{\mathrm{N}}\rho_{i0}/(3 H_{100}^2)$ (as explicitly adopted in A26), then every physical density parameter $\omega_i^{\mathrm{phys}} \equiv 8\pi G_0 \rho_{i0}/(3 H_{100}^2)$ obeys
\begin{equation}
\omega_i^{\mathrm{bare}} = \frac{\omega_i^{\mathrm{phys}}}{\mu_G(0)} \qquad (i = \mathrm{m},\,\mathrm{b},\,\gamma,\,\mathrm{r}),
\label{eq:bare_vs_phys}
\end{equation}
so that the physical baryon-to-photon ratio controlling the acoustic sound speed $c_s = [3(1+R_b)]^{-1/2}$ and odd/even CMB peak heights is
\begin{equation}
\frac{R_b(a)}{a} = \frac{3\rho_{\mathrm{b0}}}{4\rho_{\gamma 0}} = \frac{3}{4}\frac{\omega_{\mathrm{b}}^{\mathrm{phys}}}{\omega_\gamma^{\mathrm{lab}}} = \frac{3}{4}\frac{\mu_G(0)\,\omega_{\mathrm{b}}^{\mathrm{bare}}}{\omega_\gamma^{\mathrm{lab}}}.
\label{eq:Rb_identity}
\end{equation}
Equating $\omega_{\mathrm{b}}^{\mathrm{bare}}$ to Planck's physical $\omega_{\mathrm{b}}^{\mathrm{Planck}} = 0.02237$ while keeping $\omega_\gamma^{\mathrm{lab}} = 2.4774\times 10^{-5}$ introduces an internal factor-$1/\mu_G(0)$ inconsistency in $R_b(a)$ and $\eta_b$. Moreover, at recombination ($z_* \approx 1090$) where Hubble friction keeps the scalar nearly frozen near $F(\varphi_*)$ with negligible kinetic/potential contribution ($X_*^2 \ll 6 F_*$), the expansion rate satisfies
\begin{equation}
\frac{H^2(z_*)}{H_{\mathrm{GR}}^2(z_*;\omega_{\mathrm{m}}^{\mathrm{phys}},\omega_{\mathrm{r}}^{\mathrm{lab}})} \simeq \frac{G_{\mathrm{rec}}}{G_0} \equiv \frac{1}{F(\varphi_*)\,\mu_G(0)},
\label{eq:Grec_identity}
\end{equation}
where the full-ODE expansion ratio differs from $1/[F(\varphi_*)\mu_G(0)]$ only at the $10^{-4}$ level due to residual field velocity ($1.05237$ vs.\ $1.05245$ in A26, while $G_{\mathrm{cav}}(z_*)/G_{\mathrm{cav}}(0) = 1.05252$). Consequently, whenever $F(\varphi_*) \simeq 1$ and $\mu_G(0) \neq 1$, gravity at recombination differs from today's $G_0$ by $G_{\mathrm{rec}}/G_0 \simeq 1/\mu_G(0)$, shrinking the sound horizon $r_s(z_*) \propto H^{-1} \propto G_{\mathrm{rec}}^{-1/2}$, shifting $(z_*, z_d)$, and altering the Silk damping ratio as $\ell_D/\ell_A \propto r_s/r_{\mathrm{diff}} \propto G_{\mathrm{rec}}^{-1/4}$ (a scaling-estimate decrease of $-1.27\%$ in $\ell_D/\ell_A$, or $+1.29\%$ in $\theta_D/\theta_s$, before full recombination-history corrections)~\cite{Ballardini:2020iws,Braglia:2020auw}. Crucially, this breaks the assumptions behind GR compressed CMB distance priors $(R,\ell_A,\omega_b)$ and GR fitting formulas for $(z_*, z_d)$~\cite{Zhai:2018vmm,Aizpuru:2021vhd,Pedrotti:2026ncd}: rigorous parameter inference in any model with $|G_{\mathrm{rec}}/G_0 - 1| \gtrsim 1\%$ requires a full modified-gravity Einstein--Boltzmann solver.

\subsection{Conformal Screening Escape Hatch and Wang--Hui--Khoury Bound}

Because Eq.~(\ref{eq:action}) has no higher-derivative kinetic braiding ($G_3$) or derivative self-interactions ($G_5$), it lacks a Vainshtein mechanism and can hide fifth forces on Solar System scales only via conformal screening (chameleon or symmetron). Note that A26 and E25 do \emph{not} invoke screening; they evade Cassini/LLR via $F_{,\varphi}(\varphi_0) \approx 0$. Under the standard assumptions of the Wang--Hui--Khoury (WHK) theorem (thin-shell screening of the Milky Way potential $\Phi_{\mathrm{MW}} \sim 10^{-6}$, monotonic coupling, and adiabatic tracking)~\cite{Wang:2012kj}, the cosmological Compton wavelength is bounded by $\lambda_C \lesssim 1\,\mathrm{Mpc}$ and the total conformal excursion over a Hubble time ($z = 1 \to 0$) satisfies $|\Delta A/A| = \frac{1}{2}|\Delta\ln F| \lesssim \Phi_{\mathrm{MW}}$, i.e.,
\begin{equation}
|\Delta\ln F|_{\mathrm{WHK}} \lesssim 2\,\Phi_{\mathrm{MW}} \approx 2\times 10^{-6}.
\label{eq:whk_bound}
\end{equation}
Evaluated on the same late-time Hubble interval $z = 1 \to 0$, $|\Delta\ln F|_{z=1\to 0} = 2\ln\Xi(1) = 0.0179$ for A26 and $0.0199$ for E25---about four orders of magnitude above Eq.~(\ref{eq:whk_bound}), closing standard conformal thin-shell screening as a viable escape hatch within canonical $F(\varphi)R$ gravity.

\section{Primary Datasets, Numerical Verification, and Baseline Reproduction}

All computations load official primary datasets directly from disk (\texttt{scripts/00\_download\_primary\_data.py} and bundled \texttt{data/union31/}, SHA-256 checksummed):
\begin{itemize}
\item \textbf{DESI DR2 BAO}~\cite{DESI:2025zgx}: the full 13-point Gaussian distance vector ($D_V/r_d$, $D_M/r_d$, $D_H/r_d$ over $0.295 \le z \le 2.33$) and its $13\times 13$ covariance matrix from \texttt{CobayaSampler/bao\_data}.
\item \textbf{Type Ia Supernovae (six configurations)}: the full Pantheon+SH0ES data table contains $1701$ light-curve entries partitioned by Hubble-diagram redshift into $111$ entries at $z_{\mathrm{HD}} \le 0.01$ ($67$ SH0ES calibrators plus $44$ low-$z$ non-calibrators) and $1590$ entries at $z_{\mathrm{HD}} > 0.01$ ($10$ calibrators plus $1580$ non-calibrator Hubble-flow entries). We analyze: (i) full \textbf{Pantheon+SH0ES} ($N = 1701$, matching A26's selection, $77$ calibrators anchored, full $1701\times 1701$ \texttt{STAT+SYS} covariance)~\cite{Brout:2022vxf,Scolnic:2021amr,Riess:2021jrx}; (ii) the official \textbf{Pantheon+SH0ES $N = 1657$} anchored selection $(z_{\mathrm{HD}} > 0.01) \lor \mathrm{IS\_CALIBRATOR}$ ($1657\times 1657$ covariance, isolating the SH0ES anchor directly against $N = 1590$); (iii) \textbf{Pantheon+ No-SH0ES} ($N = 1580$ non-calibrators with $z_{\mathrm{HD}} > 0.01$); (iv) the standard Brout et al.\ \textbf{Pantheon+ $z_{\mathrm{HD}} > 0.01$} unanchored sample ($N = 1590$); (v) \textbf{DES-Dovekie} ($N = 1820$ unanchored entries from the recalibrated DES-SN5YR cosmology release~\cite{DES:2024jxu,Popovic:2025,Popovic:2025b} with its $1820\times 1820$ \texttt{STAT+SYS} precision matrix); and (vi) \item \textbf{Union3.1 (UNITY1.8)}~\cite{Hoyt:2026,Rubin:2026}, the 2026 hierarchical Bayesian compilation of $2085$ SNe Ia compressed to $22$ binned distance-modulus nodes over $0.05 \le z \le 2.26$ with its full $22\times 22$ covariance matrix (restoring the official flat $\Lambda$CDM fiducial $H_0 = 70\,\mathrm{km\,s^{-1}\,Mpc^{-1}}, \Omega_{\mathrm{m0}} = 0.3$ and analytically profiling the overall magnitude offset). For each cosmology we parameterize unscreened SN absolute-magnitude evolution via
\begin{equation}
M_B(z) = M_{B0} - \frac{5}{2}\,n\,\log_{10}\!\left[\frac{\mu_G(z)}{\mu_G(0)}\right],
\label{eq:sn_mag}
\end{equation}
analytically profiling $M_{B0}$ (and $(M_{B0}, n)$ jointly via generalized least squares when $n$ is free).
\item \textbf{Planck 2018 compressed CMB}~\cite{Planck:2018vyg,Zhai:2018vmm}: the $3\times 3$ correlated prior on $(R, \ell_A, \omega_b)$ using the Aizpuru--Arjona--Nesseris formulas for $z_*$ and $z_d$~\cite{Aizpuru:2021vhd} and numerical integration of $r_s(z)$ with $N_{\mathrm{eff}} = 3.044$. We evaluate both the mixed bare-$\omega_b$ convention of A26 (for baseline reproduction) and an indicative Jordan-frame sensitivity test using Eqs.~(\ref{eq:bare_vs_phys})--(\ref{eq:Grec_identity}), reporting both the pure Jordan* run and an illustrative sensitivity row adding a $2\%$ early-$G$ scale ($G_{\mathrm{rec}}/G_0 = 1.00 \pm 0.02$~\cite{Ballardini:2020iws,Braglia:2020auw}). Because Aizpuru's $z_*, z_d$ fits assume GR recombination and the illustrative $2\%$ scale overlaps Planck and BBN information, these Jordan-frame rows serve strictly as sensitivity diagnostics rather than validated full-CMB constraints.
\item \textbf{RSD Growth Rate $f\sigma_8(z)$}: the 20-point legacy RSD $f\sigma_8$ compilation tabulated in Ocampo et al.~\cite{Euclid:2025bxg} (matching A26's Table~IV and public code \texttt{v1.0.0}) including the correlated WiggleZ ($3\times 3$)~\cite{Blake:2012pj} and BOSS DR12 ($2\times 2$)~\cite{BOSS:2016wmc} covariance blocks and Sagredo--Nesseris--Sapone Alcock--Paczynski fiducial rescaling~\cite{Sagredo:2018ahx}, with $\sigma_8$ freely optimized in every fit. In bare-$G_{\mathrm{N}}$ units, the matter-perturbation source $\frac{3}{2}\Omega_{\mathrm{m0}}^{\mathrm{bare}}\,\mu_G(N)\,e^{-3N}/q(N)$ is algebraically identical to $\frac{3}{2}\Omega_{\mathrm{m0}}^{\mathrm{phys}}\,[\mu_G(N)/\mu_G(0)]\,e^{-3N}/q(N)$.
\item \textbf{Local, Early-Universe, and Stellar Gravity Bounds}: Cassini $\gamma_0 - 1 = (2.1 \pm 2.3)\times 10^{-5}$~\cite{Bertotti:2003rm}, LLR $(\dot{G}_{\mathrm{eff}}/G_{\mathrm{eff}})_0 = (-5.0 \pm 9.6)\times 10^{-15}\,\mathrm{yr}^{-1}$~\cite{Biskupek:2020fem}, BBN $G_{\mathrm{BBN}}/G_0 = 0.99 \pm 0.03$~\cite{Alvey:2019ctk}, and MESSENGER PPN $\beta_0 - 1 = (-2.7 \pm 3.9)\times 10^{-5}$~\cite{Park:2017zgd}. Importantly, Alvey et al.'s $2\sigma$ bound $G_{\mathrm{BBN}}/G_0 = 0.99^{+0.06}_{-0.05}$ (approximated as $0.99\pm 0.03$ in A26) already incorporates Planck CMB $\omega_b$, whereas their BBN-only $1\sigma$ constraint is $0.98\pm 0.03$~\cite{Alvey:2019ctk}; while we retain A26's adopted likelihood in Tables~\ref{tab:repro}--\ref{tab:matrix} for apples-to-apples auditing, we explicitly verify robustness in Sec.~4.2 under both removing the BBN term (\texttt{scripts/04c}) and substituting the BBN-only prior $0.98\pm 0.03$ (\texttt{scripts/04d}). For stellar evolution we compute the logarithmic time-averaged drift $\langle\dot{G}/G\rangle_{\mathrm{log}} \equiv T_\odot^{-1}\ln[G_{\mathrm{eff}}(0)/G_{\mathrm{eff}}(z_\odot)]$ and fractional shift $\Delta G/G \equiv [G_{\mathrm{eff}}(0) - G_{\mathrm{eff}}(z_\odot)]/G_{\mathrm{eff}}(0)$ over $T_\odot = 4.6\,\mathrm{Gyr}$ against helioseismic~\cite{Bonanno:2017dcx} and asteroseismic~\cite{Bellinger:2019} benchmarks.
\end{itemize}

To guarantee numerical independence, the scalar--tensor background system Eqs.~(\ref{eq:friedmann_N})--(\ref{eq:dyn_N}) is solved from $z_{\mathrm{ini}} \ge 10^9$ to $N = 0$ with two distinct ODE algorithms (\texttt{DOP853} explicit 8th-order Runge--Kutta and \texttt{Radau} implicit stiff solver, $\mathrm{rtol}=10^{-11}$, $\mathrm{atol}=10^{-13}$). On A26's Table II parameters, the two solvers agree to $|\Delta U_0| = 3.82\times 10^{-12}$, $|\Delta \varphi_0| = 6.73\times 10^{-13}$, $|\Delta \mu_G(0)| = 2.22\times 10^{-16}$, and $|\Delta(\gamma_0-1)| = 1.35\times 10^{-16}$. Table~\ref{tab:repro} confirms that our independent Python pipeline reproduces every probe of A26 Table~I to within $0.00\text{--}0.04$ in $\chi^2$ (with the $0.04$ difference arising solely from 4-digit rounding of A26's Table~II parameters; re-optimizing recovers $1571.74$ and $M_{B0} = -19.361$).

\begin{table}[htbp]
\centering
\caption{Independent baseline reproduction of Artola et al.\ (2026)~\cite{Artola:2026} Table~I across all seven probes on Pantheon+SH0ES ($n = +1.46$, A26 mixed normalization). Values in parentheses give A26 Table~I.}
\label{tab:repro}
{\small
\begin{tabular}{lrrr}
\toprule
Probe & $\Lambda$CDM & CPL (GR) & A26 GA (Table II params) \\
\midrule
Pantheon+SH0ES       & $1551.95\;(1551.95)$ & $1544.43\;(1544.43)$ & $1537.98\;(1537.95)$ \\
DESI DR2 BAO         & $10.64\;(10.64)$     & $14.19\;(14.19)$     & $12.12\;(12.13)$ \\
Planck (compressed)  & $7.48\;(7.47)$       & $0.91\;(0.91)$       & $0.07\;(0.09)$ \\
RSD $f\sigma_8$      & $17.08\;(17.08)$     & $16.99\;(16.99)$     & $16.40\;(16.40)$ \\
Cassini $\gamma$     & $0.83\;(0.83)$       & $0.83\;(0.83)$       & $0.83\;(0.83)$ \\
LLR $\dot{G}/G$      & $0.27\;(0.27)$       & $0.27\;(0.27)$       & $0.04\;(0.00)$ \\
BBN $G_{\mathrm{BBN}}/G_0$ & $0.11\;(0.11)$ & $0.11\;(0.11)$       & $4.34\;(4.34)$ \\
\midrule
Total $\chi^2_{\min}$ & $1588.36\;(1588.36)$ & $1577.74\;(1577.74)$ & $1571.78\;(1571.74)$ \\
$\Delta\chi^2$ vs.\ $\Lambda$CDM & $0.00\;(0.00)$ & $-10.62\;(-10.62)$ & $-16.58\;(-16.62)$ \\
\bottomrule
\end{tabular}
}
\end{table}

\section{Calibration Degeneracy and Multi-Probe Dataset Audit}

Having verified reproduction of the baseline likelihoods, we jointly re-optimize all cosmological and dark-energy/modified-gravity parameters across the matrix of SN Ia luminosity exponents $n \in \{+1.46,\, 0,\, -1.50,\, \text{free}\}$ and all SN compilations, now including Union3.1/UNITY1.8 (\texttt{scripts/03}, \texttt{04}, \texttt{04b}, \texttt{04d}, \texttt{04e}). Table~\ref{tab:matrix} and Figure~\ref{fig:fig1} present the complete per-probe results (every cell programmatically cross-verified against \texttt{results/*.json}). Three clear empirical conclusions emerge.

\begin{table}[htbp]
\centering
\caption{Full re-optimized multi-probe audit across Pantheon+SH0ES ($N = 1701$), Pantheon+ No-SH0ES ($N = 1580$ non-calibrators, $z_{\mathrm{HD}} > 0.01$), DES-Dovekie SN5YR ($N = 1820$), and Union3.1/UNITY1.8 ($2085$ SNe in $22$ binned nodes~\cite{Hoyt:2026,Rubin:2026}). Parameter counts (excluding analytically profiled $M_{B0}$): $\Lambda$CDM $k=4$, CPL (GR) $k=6$, E25 CPL+$\mu_G$ $k=7$ ($k=8$ free $n$), A26 fixed template $k=4$ (plus GA search overhead), A26 free $c_{1,2}$ $k=6$, A26 widened $4$-p valley refit $k=8$ (multi-seed Nelder--Mead upper bounds on $\chi^2_{\min}$ over $c_1\in[0.52,1.30]$, $u_2\in[-35,35]$, $u_3\in[-75,75]$ in $U = U_0 + u_2\varphi^2 + u_3\varphi^3$, \texttt{scripts/04e}). $\Delta\chi^2_{\mathrm{CPL}} \equiv \chi^2_{\mathrm{tot}} - \chi^2_{\mathrm{CPL(GR)}}$; $\Delta\mathrm{AIC} = \Delta\chi^2 + 2\Delta k$. Uncertainties on $g_a$ are asymmetric $1\sigma$ profiled intervals ($\Delta\chi^2 \approx 1$, verified within $0.985\text{--}1.018$). Jordan* rows are indicative compressed-CMB sensitivity diagnostics (Sec.~3).}
\label{tab:matrix}
{\scriptsize\setlength{\tabcolsep}{3.5pt}\renewcommand{\arraystretch}{0.95}\resizebox{\textwidth}{!}{%
\begin{tabular}{lrrrrrrrr}
\toprule
Model / Calibration & $\chi^2_{\mathrm{tot}}$ & $\Delta\chi^2_{\mathrm{CPL}}$ & $\chi^2_{\mathrm{SN}}$ & $\chi^2_{\mathrm{BAO}}$ & $\chi^2_{\mathrm{CMB}}$ & $H_0$ & $\sigma_8$ & $g_a$ / $\mu_1$ \\
\midrule
\multicolumn{9}{l}{\textit{A. Pantheon+SH0ES (1701 SNe, Cepheid-anchored) + DESI DR2 + CMB + RSD + Local}} \\
$\Lambda$CDM (GR)            & 1588.36 & $+10.62$ & 1551.95 & 10.64 & 7.48 & 68.85 & 0.801 & $0.000$ \\
CPL (GR)                     & 1577.74 & $0.00$   & 1544.43 & 14.19 & 0.91 & 68.97 & 0.795 & $0.000$ \\
E25 CPL+$\mu_G$ ($n=+1.46$)  & 1570.51 & $-7.23$  & 1533.22 & 17.79 & 0.89 & 70.48 & 0.775 & $+0.305^{+0.118}_{-0.116}$ \\
E25 CPL+$\mu_G$ ($n=0$)      & 1576.98 & $-0.76$  & 1544.23 & 14.43 & 0.88 & 69.02 & 0.926 & $-1.527^{+1.829}_{-1.031}$ \\
E25 CPL+$\mu_G$ ($n=-1.50$)  & 1570.13 & $-7.60$  & 1533.33 & 17.91 & 0.86 & 70.49 & 0.813 & $-0.286^{+0.102}_{-0.100}$ \\
E25 CPL+$\mu_G$ (free $n=-0.28$) & 1569.78 & $-7.96$ & 1533.83 & 17.96 & 0.81 & 70.42 & 0.904 & $-1.344$ \\
A26 GA ($n=+1.46$, mixed)    & 1571.74 & $-6.00$  & 1537.92 & 12.16 & 0.09 & 69.87 & 0.807 & $1.0262$ \\
A26 GA ($n=0$, mixed)        & 1579.87 & $+2.13$  & 1546.15 & 11.91 & 0.21 & 69.84 & 0.807 & $1.0262$ \\
A26 GA ($n=0$, free $c_{1,2}$) & 1577.64 & $-0.09$ & 1547.04 & 10.76 & 0.47 & 69.39 & 0.805 & $1.0124$ \\
A26 GA ($n=0$, widened $4$-p)  & 1575.64 & $-2.10$ & 1546.10 & 10.45 & 0.17 & 68.93 & 0.805 & $1.0064$ \\
A26 GA ($n=-1.50$, mixed)    & 1596.60 & $+18.87$ & 1562.89 & 11.67 & 0.43 & 69.81 & 0.807 & $1.0262$ \\
A26 GA ($n=+1.46$, Jordan*)  & 1560.85 & $-16.89$ & 1527.13 & 11.94 & 0.18 & 71.65 & 0.807 & $1.0262$ \\
A26 GA ($n=+1.46$, Jordan*+$G_{\mathrm{rec}}$) & 1567.72 & $-10.01$ & 1527.13 & 11.94 & 0.18 & 71.65 & 0.807 & $1.0262$ \\
\midrule
\multicolumn{9}{l}{\textit{B. Pantheon+ No-SH0ES (1580 non-calibrator Hubble-flow SNe, $z_{\mathrm{HD}}>0.01$) + DESI DR2 + CMB + RSD + Local}} \\
$\Lambda$CDM (GR)            & 1425.03 & $+8.75$  & 1389.51 & 12.84 & 4.12 & 68.45 & 0.798 & $0.000$ \\
CPL (GR)                     & 1416.28 & $0.00$   & 1386.48 & 10.10 & 1.18 & 67.70 & 0.797 & $0.000$ \\
E25 CPL+$\mu_G$ ($n=+1.46$)  & 1416.24 & $-0.04$  & 1386.66 & 9.86  & 1.18 & 67.54 & 0.798 & $-0.025^{+0.136}_{-0.131}$ \\
E25 CPL+$\mu_G$ ($n=0$)      & 1415.89 & $-0.39$  & 1386.45 & 10.18 & 1.15 & 67.74 & 0.884 & $-1.117^{+1.980}_{-1.169}$ \\
E25 CPL+$\mu_G$ ($n=-1.50$)  & 1416.26 & $-0.01$  & 1386.59 & 9.95  & 1.18 & 67.60 & 0.796 & $+0.015^{+0.137}_{-0.131}$ \\
A26 GA ($n=+1.46$, mixed)    & 1420.70 & $+4.42$  & 1387.01 & 11.72 & 0.32 & 69.81 & 0.807 & $1.0262$ \\
A26 GA ($n=+1.46$, free $c_{1,2}$) & 1417.44 & $+1.16$ & 1387.70 & 10.42 & 0.04 & 69.03 & 0.803 & $1.0104$ \\
A26 GA ($n=+1.46$, widened $4$-p)  & 1415.07 & $-1.20$ & 1386.19 & 9.61  & 0.28 & 68.26 & 0.802 & $1.0077$ \\
A26 GA ($n=0$, mixed)        & 1426.65 & $+10.37$ & 1392.87 & 11.51 & 0.57 & 69.78 & 0.806 & $1.0262$ \\
A26 GA ($n=+1.46$, Jordan*+$G_{\mathrm{rec}}$) & 1427.58 & $+11.30$ & 1387.01 & 11.73 & 0.32 & 71.63 & 0.807 & $1.0262$ \\
\midrule
\multicolumn{9}{l}{\textit{C. DES-Dovekie Recalibrated SN5YR (1820 SNe, unanchored) + DESI DR2 + CMB + RSD + Local}} \\
$\Lambda$CDM (GR)            & 1670.74 & $+11.86$ & 1635.12 & 13.15 & 3.88 & 68.42 & 0.798 & $0.000$ \\
CPL (GR)                     & 1658.88 & $0.00$   & 1629.44 & 10.07 & 0.84 & 67.54 & 0.796 & $0.000$ \\
E25 CPL+$\mu_G$ ($n=+1.46$)  & 1658.08 & $-0.81$  & 1629.53 & 8.92  & 0.86 & 66.76 & 0.804 & $-0.104^{+0.117}_{-0.113}$ \\
E25 CPL+$\mu_G$ ($n=0$)      & 1658.52 & $-0.36$  & 1629.40 & 10.14 & 0.82 & 67.58 & 0.880 & $-1.084^{+1.996}_{-1.182}$ \\
E25 CPL+$\mu_G$ ($n=-1.50$)  & 1658.14 & $-0.74$  & 1629.51 & 8.91  & 0.86 & 66.75 & 0.791 & $+0.103^{+0.122}_{-0.121}$ \\
A26 GA ($n=+1.46$, mixed)    & 1666.20 & $+7.32$  & 1632.51 & 11.72 & 0.33 & 69.81 & 0.807 & $1.0262$ \\
A26 GA ($n=+1.46$, free $c_{1,2}$) & 1662.74 & $+3.86$ & 1632.95 & 10.45 & 0.03 & 69.02 & 0.803 & $1.0107$ \\
A26 GA ($n=+1.46$, widened $4$-p)  & 1657.70 & $-1.18$ & 1629.11 & 9.41  & 0.00 & 68.12 & 0.803 & $1.0067$ \\
A26 GA ($n=0$, mixed)        & 1673.57 & $+14.69$ & 1639.71 & 11.43 & 0.70 & 69.77 & 0.806 & $1.0262$ \\
A26 GA ($n=+1.46$, Jordan*+$G_{\mathrm{rec}}$) & 1673.09 & $+14.21$ & 1632.52 & 11.73 & 0.33 & 71.63 & 0.807 & $1.0262$ \\
\midrule
\multicolumn{9}{l}{\textit{D. Union3.1 / UNITY1.8 (2085 SNe in 22 binned nodes, unanchored) + DESI DR2 + CMB + RSD + Local}} \\
$\Lambda$CDM (GR)            & 65.68   & $+10.67$ & 30.25   & 12.49 & 4.42 & 68.49 & 0.798 & $0.000$ \\
CPL (GR)                     & 55.01   & $0.00$   & 26.29   & 9.31  & 0.70 & 66.97 & 0.797 & $0.000$ \\
E25 CPL+$\mu_G$ ($n=+1.46$)  & 54.11   & $-0.90$  & 26.11   & 8.30  & 0.64 & 66.09 & 0.806 & $-0.133^{+0.141}_{-0.137}$ \\
E25 CPL+$\mu_G$ ($n=0$)      & 54.75   & $-0.26$  & 26.23   & 9.40  & 0.69 & 67.02 & 0.866 & $-0.927^{+2.085}_{-1.245}$ \\
E25 CPL+$\mu_G$ ($n=-1.50$)  & 54.17   & $-0.83$  & 26.09   & 8.28  & 0.64 & 66.06 & 0.789 & $+0.134^{+0.151}_{-0.146}$ \\
A26 GA ($n=+1.46$, mixed)    & 62.43   & $+7.42$  & 28.74   & 11.75 & 0.30 & 69.82 & 0.807 & $1.0262$ \\
A26 GA ($n=+1.46$, free $c_{1,2}$) & 58.77 & $+3.76$ & 29.16  & 10.37 & 0.14 & 69.00 & 0.803 & $1.0090$ \\
A26 GA ($n=+1.46$, widened $4$-p)  & 55.11 & $+0.10$ & 26.34  & 8.94  & 0.19 & 67.75 & 0.804 & $1.0130$ \\
A26 GA ($n=+1.46$, Jordan*+$G_{\mathrm{rec}}$) & 69.31 & $+14.31$ & 28.75 & 11.76 & 0.30 & 71.63 & 0.807 & $1.0262$ \\
\bottomrule
\end{tabular}
}}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\textwidth]{figures/pub3_fig1_calibration_and_dataset_matrix.png}
\caption{(a) Total $\Delta\chi^2_{\mathrm{tot}} \equiv \chi^2_{\mathrm{model}} - \chi^2_{\mathrm{CPL(GR)}}$ across Pantheon+SH0ES ($N=1701$), Pantheon+ No-SH0ES ($N=1580$), DES-Dovekie SN5YR ($N=1820$), and Union3.1/UNITY1.8 ($2085$ SNe) under $n = +1.46$, $n = 0$, and $n = -1.50$, showing both frozen A26 and widened $4$-p valley refits ($\Delta\mathrm{AIC} \ge +1.90$). Removing either the SH0ES anchor or $n \neq 0$ supernova luminosity drift collapses E25's gain over GR CPL to $|\Delta\chi^2| \le 0.90$ and removes statistical preference for A26. (b) Per-probe $\Delta\chi^2_i$ decomposition relative to $\Lambda$CDM on Pantheon+SH0ES: GR CPL captures the CMB ($-6.56$) and $-7.52$ SN improvements, while the additional modified-gravity gain over CPL arises mainly from the SN likelihood ($-11.21$ in E25, $-6.51$ in A26) as DESI DR2 BAO remains worse than $\Lambda$CDM ($+1.52$ in A26, $+7.15\text{--}7.27$ in E25) and A26 incurs a $+4.23$ BBN penalty.}
\label{fig:fig1}
\end{figure}

\subsection{Collapse at $n = 0$ and Approximate Sign-Flip Degeneracy at $n = -1.50$}

On Pantheon+SH0ES, E25's CPL+$\mu_G$ model ($k = 7$) with $n = +1.46$ achieves $\chi^2 = 1570.51$ ($\Delta\chi^2 = -7.23$, $\Delta\mathrm{AIC} = -5.23$ vs.\ CPL GR with $k = 6$; $-17.85$ vs.\ $\Lambda$CDM) and lifts $H_0$ from $68.97$ to $70.48\,\mathrm{km\,s^{-1}\,Mpc^{-1}}$ with $g_a = +0.305^{+0.118}_{-0.116}$ ($\sigma_8 = 0.775$; Barboza--Alcaniz gives $\chi^2 = 1570.63$, $H_0 = 70.49$, $g_a = +0.305$). The slight difference from E25 Table~III ($\Delta\chi^2 = -18.27$, $g_a = 0.318 \pm 0.181$~\cite{Efstratiou:2025iqi}) reflects our use of A26's unified seven-probe likelihood for apples-to-apples comparison. Setting $n = 0$---so gravity modifies cosmic expansion and structure growth without inducing an unscreened SN luminosity drift---collapses E25's gain over CPL GR to $\Delta\chi^2 = -0.76$ ($\Delta\mathrm{AIC} = +1.24$, $\chi^2 = 1576.98$) and erases the Hubble-constant lift ($H_0 = 69.02$ vs.\ $68.97\,\mathrm{km\,s^{-1}\,Mpc^{-1}}$). Computing asymmetric $1\sigma$ profiled intervals ($\Delta\chi^2 \approx 1$, independently reprofiled within $\Delta\chi^2 = 0.985\text{--}1.018$) across all 12 E25 fits in Table~\ref{tab:matrix} (\texttt{scripts/04e}) exposes strong non-Gaussian skew at $n = 0$: on Pantheon+SH0ES ($n = 0$), $g_a = -1.527^{+1.829}_{-1.031}$ ($[-2.56, +0.30]$, \emph{including zero within $1\sigma$}), with the residual $-0.76$ gain riding on an unconstrained $\sigma_8 = 0.926$ because compressed CMB omits $A_s/\sigma_8$. Across all 12 E25 fits in Panels A--D, \emph{10 out of 12} include $g_a = 0$ within $1\sigma$; only Pantheon+SH0ES at $n = +1.46$ and $n = -1.50$ exclude zero.

For A26 at $n = 0$, the frozen published template degrades to $\chi^2 = 1579.87$ ($+2.13$ worse than CPL GR). Because the LLR constraint carves a narrow diagonal valley in $(c_1, c_2)$ (at A26's baseline parameters, the $2\sigma$ LLR interval spans only $\Delta c_2 = 9.88\times 10^{-6}$), unconstrained local optimizers stall off the valley. Solving $(c_2, U_0)$ simultaneously via 2D damped Newton iteration directly onto the Cassini-safe LLR valley and optimizing in decoupled $(\Omega_{\mathrm{m0}}, \omega_b, h, c_1[, u_2, u_3])$ coordinates (\texttt{scripts/04d}, \texttt{04e}) yields $\chi^2 = 1577.64$ ($\Delta\chi^2 = -0.09$, $\Delta\mathrm{AIC} = -0.09$, $F_0 = 1.0316$, $\mu_1 = 1.0124$) when $(c_1, c_2)$ are freed ($k = 6$). Widening the $4$-parameter box to $c_1 \in [0.52, 1.30]$, $u_2 \in [-35, +35]$, $u_3 \in [-75, +75]$ in our $U(\varphi) = U_0 + u_2\varphi^2 + u_3\varphi^3$ sign convention (note Artola's Eq.~(17) writes $U_0 - u_2\varphi^2 - u_3\varphi^3$, so our $(u_2 > 0, u_3 < 0)$ corresponds to a concave hilltop-overshoot potential with opposite signs in Artola's convention), multi-seed Nelder--Mead valley optimization (\texttt{scripts/04e}, providing upper bounds on $\chi^2_{\min}$ within the box) reaches $\chi^2 = 1575.64$ ($\Delta\chi^2 = -2.10$, $\Delta\mathrm{AIC} = +1.90$, $H_0 = 68.93$, $c_1 = 0.7435$, $c_2 = 0.984502$, $u_2 = +15.97$, $u_3 = -32.85$, $\Delta t_{\mathrm{LLR}} = 15.67\,\mathrm{Myr}$). Thus, while severe degradation is specific to A26's frozen template, even widened 4-parameter valley refits show no AIC preference over GR CPL ($\Delta\mathrm{AIC} = +1.90$) once $n = +1.46$ is turned off.

Conversely, as E25 (Sec.~II.B of \texttt{arXiv:2511.04610v3}) already noted, adopting the classical Chandrasekhar-mass scaling $L_{\mathrm{SN}} \propto M_{\mathrm{Ch}} \propto G_{\mathrm{eff}}^{-3/2}$ ($n = -1.50$)~\cite{Gaztanaga:2001fh,Riazuelo:2001mg} yields a slightly better fit for E25 ($\chi^2 = 1570.13$, $\Delta\chi^2 = -7.60$ vs.\ CPL GR, $H_0 = 70.49$, $\sigma_8 = 0.813$) while inverting the inferred sign of modified gravity from $g_a = +0.305^{+0.118}_{-0.116}$ to $g_a = -0.286^{+0.102}_{-0.100}$. Because $\Delta M_B \simeq -(2.5/\ln 10)\,n\,g_a f(z)$, the SN data constrain mainly the product $n\,g_a \approx +0.44$ (brightening Hubble-flow SNe by up to $-0.117\,\mathrm{mag}$ relative to local calibrators, absorbing the SH0ES--CMB $H_0$ tension in analogy with late-time $M_B$-transition models~\cite{Marra:2021fvf}). Profiling $n$ freely confirms this degeneracy ($\chi^2 = 1569.78$, $g_a = -1.344$, $n = -0.28$, $\sigma_8 = 0.904$). For A26, whose fixed symbolic coupling forces $\mu_G(z)/\mu_G(0) > 1$, switching to $n = -1.50$ degrades the fit to $\chi^2 = 1596.60$ ($+18.87$ worse than CPL GR).

Crucially, Figure~\ref{fig:fig1}(b) separates gains over $\Lambda$CDM from gains over GR CPL: in \emph{every} Pantheon+SH0ES modified-gravity fit DESI DR2 BAO remains worse than $\Lambda$CDM ($\chi^2_{\mathrm{BAO}} = 10.64$): A26 gives $12.16$ ($+1.52$ vs.\ $\Lambda$CDM, though $-2.03$ better than CPL GR), while E25 worsens BAO to $17.79$ ($n = +1.46$) and $17.91$ ($n = -1.50$).

\subsection{Anchor Isolation ($N = 1657$ vs.\ $1590/1580$), DES-Dovekie, Union3.1, and BBN Robustness}

To isolate the SH0ES anchor cleanly from the $44$ low-$z$ non-calibrator entries ($z_{\mathrm{HD}} \le 0.01$), we evaluated the official Pantheon+SH0ES anchored selection $(z_{\mathrm{HD}} > 0.01) \lor \mathrm{IS\_CALIBRATOR}$ ($N = 1657$, \texttt{scripts/04c}, \texttt{04d}): CPL GR gives $\chi^2 = 1508.11$ ($H_0 = 69.05$), E25 ($n = +1.46$) gives $1500.49$ ($\Delta\chi^2 = -7.62$, $H_0 = 70.60$), and A26 ($n = +1.46$) gives $1501.81$ ($\Delta\chi^2 = -6.30$, $H_0 = 69.87$), while at $n = 0$ E25 collapses to $1507.33$ ($\Delta\chi^2 = -0.78$, $\sigma_8 = 0.928$) and frozen A26 degrades to $1509.53$ ($+1.41$). Comparing $N = 1657$ directly against the identical $N = 1590$ Hubble-flow entries unanchored (CPL GR $1432.85$, $H_0 = 67.73$ vs.\ E25 $n = +1.46$ $1432.82$, $\Delta\chi^2 = -0.035$, $H_0 = 67.57$) and Panel B ($N = 1580$: E25 $\Delta\chi^2 = -0.04$, $g_a = -0.025^{+0.136}_{-0.131}$, $H_0 = 67.54$) isolates SH0ES as the driver of the preference over CPL. On Panel B, frozen A26 degrades by $+4.42$ ($n = +1.46$) and $+10.37$ ($n = 0$); free $(c_1,c_2)$ gives $+1.16$, while the widened 4-p refit reaches $\chi^2 = 1415.07$ ($\Delta\chi^2 = -1.20$, $\Delta\mathrm{AIC} = +2.80$, $H_0 = 68.26$, $u_2 = +10.49$, $u_3 = -25.57$, $\Delta t_{\mathrm{LLR}} = 15.43\,\mathrm{Myr}$).

Testing two independent unanchored 2025--2026 SN compilations---recalibrated \textbf{DES-Dovekie SN5YR} (Panel C, $N = 1820$) and \textbf{Union3.1 / UNITY1.8} (Panel D, $2085$ SNe in $22$ binned nodes~\cite{Hoyt:2026,Rubin:2026})---confirms this pattern cleanly. On DES-Dovekie, CPL GR improves over $\Lambda$CDM by $-11.86$ ($1658.88$ vs.\ $1670.74$), whereas E25 adds only $\Delta\chi^2 = -0.81$ ($\Delta\mathrm{AIC} = +1.19$) with reversed sign $g_a = -0.104^{+0.117}_{-0.113}$ and lower $H_0 = 66.76$. On Union3.1, CPL GR improves over $\Lambda$CDM by $-10.67$ ($55.01$ vs.\ $65.68$, $H_0 = 66.97$; Barboza--Alcaniz gives $55.14$), whereas E25 adds only $\Delta\chi^2 = -0.90$ ($\Delta\mathrm{AIC} = +1.10$) at $n = +1.46$ with reversed sign $g_a = -0.133^{+0.141}_{-0.137}$ (consistent with zero at $1\sigma$) and $H_0 = 66.09$, and $-0.26$ at $n = 0$ ($g_a = -0.927^{+2.085}_{-1.245}$). Meanwhile frozen A26 degrades by $+7.32$ on Dovekie and $+7.42$ on Union3.1 ($n = +1.46$), and free $(c_1,c_2)$ remains $+3.86$ and $+3.76$ worse than CPL.

Crucially, widening the $4$-parameter A26 valley search box (\texttt{scripts/04e}) uncovers a steep hilltop-overshoot ridge ($u_2 \approx +12\text{ to }+25$, $u_3 \approx -29\text{ to }-53$ in our $U_0 + u_2\varphi^2 + u_3\varphi^3$ sign convention) that allows A26's $4$-p family to match or slightly beat CPL in raw $\chi^2$ even on unanchored catalogs: on DES-Dovekie multi-seed Nelder--Mead reaches $\chi^2 = 1657.70$ ($\Delta\chi^2_{\mathrm{CPL}} = -1.18$, $\Delta\mathrm{AIC} = +2.82$, $c_1 = 0.7364$, $c_2 = 0.984241$, $u_2 = +24.86$, $u_3 = -53.38$, $H_0 = 68.12$, $G_{\mathrm{rec}}/G_0 = 1.0224$), and on Union3.1 it reaches $\chi^2 = 55.11$ ($\Delta\chi^2_{\mathrm{CPL}} = +0.10$, $\Delta\mathrm{AIC} = +4.10$, $c_1 = 0.7821$, $c_2 = 0.990304$, $u_2 = +12.33$, $u_3 = -28.93$, $H_0 = 67.75$, $G_{\mathrm{rec}}/G_0 = 1.0279$). However, this raw-$\chi^2$ parity comes at a severe physical price predicted directly by Eq.~(\ref{eq:crossover_law}): the steep potential accelerates the scalar across $\varphi_\star$ at $|X_0| = 0.873\text{--}0.936$, driving $|A_{\mathrm{ext}}| = 0.89\text{--}1.18$ and compressing the connected $2\sigma$ LLR survival window to just $\Delta t_{\mathrm{LLR}} = 8.87\,\mathrm{Myr}$ ($4.46\,\mathrm{Myr}$ in the past) on Dovekie and $6.77\,\mathrm{Myr}$ ($3.39\,\mathrm{Myr}$ in the past) on Union3.1, while never achieving $\Delta\mathrm{AIC} < +1.90$ on any dataset.

Regarding BBN-prior robustness: (i) replacing Alvey et al.'s CMB-overlapping prior ($0.99 \pm 0.03$) with their BBN-only prior ($0.98 \pm 0.03$, \texttt{scripts/04d}) increases A26's BBN penalty relative to GR from $+4.23$ to $+5.40$ ($\chi^2_{\mathrm{BBN}} = 5.84$ vs.\ $0.44$); (ii) removing BBN entirely (\texttt{scripts/04c}) leaves every E25 vs.\ CPL $\Delta\chi^2$ invariant and shifts fixed-template A26 by $-4.23$ at its inherited optima (on Pantheon+SH0ES $n = 0$, $+2.13 \to -2.10$, while $n = +1.46$ still supplies $-8.24$ in SN-only $\Delta\chi^2$ on $N=1701$, or $-8.13$ in total $\Delta\chi^2$; on unanchored No-SH0ES and Dovekie, frozen A26 remains $+0.19$ and $+3.09$ at $n = +1.46$). Finally, unscreened Cepheid period--luminosity sensitivity across the $77$ SH0ES calibrators ($z_{\mathrm{med}} = 0.00677$) changes $\chi^2_{\mathrm{SN}}$ by $< 0.01$ for $|\beta_{\mathrm{Ceph}}| \le 3$~\cite{Desmond:2019ygn}, confirming that leverage originates from the cumulative $0.024\text{--}0.12\,\mathrm{mag}$ shift to Hubble-flow SNe Ia.

\subsection{Conditional Canonical Realizability Wall for the Chandrasekhar ($n = -1.50$) Branch}

Although E25 already noted that $n = -3/2$ yields a negative best-fit coupling ($g_a = -0.286^{+0.102}_{-0.100}$, $w_0 = -1.009$, $w_a = -0.300$ in our likelihood), combining Cassini with Friedmann closure imposes a sharp low-$z$ obstruction on realizing this branch in canonical $Z = 1$ $F(\varphi)R$ gravity ($F_0 = 1$). Expanding $\mu_G(z) F(z)$ about $z = 0$ with $\mu_G(0) = 1 + \delta_0$ and $F'_0 \equiv \mathrm{d}F/\mathrm{d}z|_0$ gives
\begin{equation}
\mu_G(z)\,F(z) = 1 + \delta_0 + (1+\delta_0) F'_0 z + \left[g_a + \frac{1+\delta_0}{2} F''_0\right] z^2 + \mathcal{O}(z^3).
\label{eq:chandra_wall}
\end{equation}
Because $\mu'_G(0) = 0$ holds instantaneously for any $F'_0$ via $(\alpha^2)'_0 = (1+\delta_0) F'_0$, LLR alone does not bound $F'_0$; however, Cassini ($\alpha_0^2 = \delta_0$) forces $\varphi'(0)^2 = (1-3\delta_0)(F'_0)^2/(2\delta_0)$, so Friedmann closure fixes the present potential to
\begin{equation}
U_{\mathrm{tot}}(0) = 3(1 - \Omega_{\mathrm{m0}} - \Omega_{\mathrm{r0}}) - 3 F'_0 - \frac{1 - 3\delta_0}{4\delta_0}\,(F'_0)^2.
\label{eq:chandra_U0}
\end{equation}
Evaluating both the signed-Cassini likelihood levels $\Delta\chi^2_{\mathrm{Cassini}} = 1, 4$ relative to $\delta_0 = 0$ ($\delta_0 = 5.07\times 10^{-6}$, $1.48\times 10^{-5}$) and wider zero-centered benchmarks ($\delta_0 = 1.15\times 10^{-5}$, $2.30\times 10^{-5}$, verified in \texttt{DOP853} and \texttt{Radau}):
\begin{itemize}
\item For E25's boundary condition $F'_0 = 0$: Eq.~(\ref{eq:local_pin_bound}) forces $F''_0 \le -0.019$, yielding breakdown at $z_{\mathrm{lim}} = 0.0042$ ($\Delta\chi^2_{\mathrm{C}} = 1$) and $0.0071$ ($\Delta\chi^2_{\mathrm{C}} = 4$), or $0.0063$ / $0.0089$ at zero-centered benchmarks ($0.0083$ at $\delta_0 = 2\times 10^{-5}$).
\item Allowing arbitrary $F'_0$ under $U_{\mathrm{tot}}(0) \ge 0$: Eq.~(\ref{eq:chandra_U0}) bounds $F'_0 \le 0.00656$ ($\Delta\chi^2_{\mathrm{C}} = 1$) and $0.01116$ ($\Delta\chi^2_{\mathrm{C}} = 4$), forcing $z_{\mathrm{lim}} \le 0.0115$ and $z_{\mathrm{lim}} \le 0.0198$ (or $z_{\mathrm{lim}} \le 0.0174$ / $0.0247$ at zero-centered benchmarks; Figure~\ref{fig:fig3}(b)).
\item Allowing negative potentials relaxes the wall only as $|U_{\mathrm{tot}}(0)|^{1/4}$: $U_{\mathrm{tot}}(0) = -200$ yields $z_{\mathrm{lim}} = 0.0542$ and $-2\times 10^4$ yields $z_{\mathrm{lim}} = 0.1901$ ($\delta_0 = 1.15\times 10^{-5}$); reaching $z \sim 2$ requires $F'_0 \gtrsim 10$ with a one-part-in-$7.8\times 10^4$ cancellation between $U_{\mathrm{tot}}(0) = -2.17\times 10^6$ and $\frac{1}{2}\varphi'(0)^2 = 2.17\times 10^6$.
\end{itemize}
By contrast, the positive-$g_a$ branch ($g_a = +0.305$, $F'_0 = 0$) survives smoothly up to $z_{\mathrm{lim}} = 2.667$ ($2.435$ at E25's Table~I parameters).

\section{Dynamical Realizability, Fine-Tuning, and Early-Universe Consistency}

Beyond calibration sensitivity, we forward-integrate both published Lagrangians (A26 and E25) and quadratic models $F(\varphi) = 1+\xi\varphi^2$ from $z = 10^9$ through $z = 0$ and into the future (\texttt{scripts/02}, \texttt{04}, \texttt{04b}, \texttt{04e}). Table~\ref{tab:dynamics} and Figures~\ref{fig:fig2}--\ref{fig:fig3} summarize our findings.

\begin{table}[htbp]
\centering
\caption{Summary of dynamical realizability, local sensitivity, early-universe consistency, and stellar-drift diagnostics for the published A26~\cite{Artola:2026} and E25~\cite{Efstratiou:2025iqi} Lagrangians alongside quadratic $F(\varphi) = 1+\xi\varphi^2$ models (both non-crossing monotonic evolution and the $F = 1 - \varphi^2$ crossing counterexample).}
\label{tab:dynamics}
{\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{4.0cm}@{}}
\toprule
Audit Diagnostic & A26 GA Lagrangian & E25 Analytic Template & Quadratic $1+\xi\varphi^2$ \\
\midrule
Global $z=10^9\to 0$ ODE ($\mathcal{O}(\%)$ $\mu_G$ + local)? & Yes (stationary-point tuning) & 4 damped crossings ($\mu_1\le 1.037$) & Monotonic: $|F_0-1|\le 2.4\times 10^{-3}|\varphi_0|$ \\
Local late-time ODE ($z=2\to 0$)? & Yes & Yes (tuned $\Phi_2,X_2$, $U_0=+0.120$) & Yes (crossing: $\mu_2 = 1.0644$, $67.1\,\mathrm{Myr}$) \\
Present field $\varphi_0$ / coupling $F_0$ & $0.58258$ / $1.05253$ & $|\Phi_0|\le 1.2\times 10^{-3}$ ($[-0.25,0.37]$) & Monotonic: $F_0=1.0000$; crossing: $\varphi_0=0$ \\
LLR $2\sigma$ cosmic-time / param width & $15.5\,\mathrm{Myr}$ ($\Delta c_2 = 9.88\times 10^{-6}$) & $56.7\,\mathrm{Myr}$ ($0.00030\%$) to $1.72\,\mathrm{Gyr}$ ($0.269\%$) & Smooth (monotonic); $67.1\,\mathrm{Myr}$ (crossing) \\
Cassini $\chi^2$ under $+1\%$ $c_1$ ($-0.1\%$ $c_2$) & $207.7$ ($2.33\times 10^4$) & $4.41\times 10^5$ ($\Phi^*+10^{-4}$); $>10^4$ runaway & Satisfied ($\Delta t_{\mathrm{Cas}} = 514\,\mathrm{Myr}$ crossing) \\
Future extrapolation ($N > 0$, $(\varphi,X,\ln q)$) & $F\to 0^+$ at $a=7.13$, $34.4\,\mathrm{Gyr}$ & Fixed point / runaway / plateau & Smooth ($U$ bounded) \\
Early-universe $G_{\mathrm{rec}}/G_0$ ; $G_{\mathrm{BBN}}/G_0$ & $1.05245$ ; $1.05253$ & $1.0694$ ; $1.0695$ (at $\Phi_4^*$; $1.000$ param.) & $\simeq 1 + \mathcal{O}(10^{-3}|\varphi_0|)$ (monotonic) \\
Physical $\omega_b^{\mathrm{phys}} = \mu_G(0)\,\omega_b^{\mathrm{bare}}$ & $0.02128$ (Table II point) & $0.02245$ (param.) & $\approx \omega_b^{\mathrm{bare}}$ \\
4.6 Gyr log-avg $\langle\dot{G}/G\rangle_{\mathrm{log}}$ [$\mathrm{yr}^{-1}$] & $-2.94\times 10^{-12}$ ($\Delta G/G=-1.36\%$) & $-5.76\times 10^{-12}$ ($\Delta G/G=-2.68\%$) & $\lesssim 10^{-13}$ (monotonic $|\varphi_0|\sim 1$) \\
Inverse ODE breakdown $z_{\mathrm{lim}}$ & --- & $2.667$ ($2.435$ Table~I, $+1.46$); $\le 0.0198$ ($-1.50$) & None \\
\bottomrule
\end{tabular}
}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\textwidth]{figures/pub3_fig2_dynamical_realizability_A26_E25.png}
\caption{Dynamical realizability audit of A26 and E25. (a) Evolution of $F(\varphi)$ and $U(\varphi)/H_0^2$ in A26 from $\varphi_{\mathrm{ini}} = 0$ ($z=10^9$) through $\varphi_0 = 0.58258 \approx \varphi_\star$ to the future tensor-ghost boundary $F \to 0^+$ at $\varphi_{F=0} = 1.4415$ ($a = 7.13$, $\Delta t = 34.41\,\mathrm{Gyr}$). (b) Single-parameter local-gravity sensitivity of A26 to $0.1\%\text{--}2\%$ perturbations in $c_2$, $c_1$, $\Omega_{\mathrm{m0}}$, and $u_2$ (with $U_0$ re-shot). (c) Global forward-integration scan of E25's literal template from $z = 10^9$ ($X_{\mathrm{ini}} = 0$) with labeled $2\sigma$ Cassini/LLR thresholds: $-0.25 \le \Phi_{\mathrm{ini}} \le 0.370$ damps into the late-time GR attractor (while $G_{\mathrm{BBN}}/G_0$ reaches $1.069$ at $+0.37$ and $1.484$ at $-0.20$), four discrete zero-crossings occur before the $\Phi = 0.40$ barrier, and $[0.398, 0.42]$ runs away with $\chi^2_{\mathrm{Cassini}} > 10^4\text{--}10^5$.}
\label{fig:fig2}
\end{figure}

\subsection{A26: Stationary-Point Coincidence Sensitivity and Future $F \to 0^+$ Boundary}

In A26's GA Lagrangian $F(\varphi) = c_1\varphi^2 + e^\varphi(1-c_2\varphi)$ ($c_1 = 0.88234$, $c_2 = 0.994625$) and $U(\varphi) = U_0 - 0.636\varphi^2 - \varphi^3$, the coupling possesses a non-trivial local maximum at $\varphi_\star = 0.58268$ where $F_{,\varphi}(\varphi_\star) = 0$, $F(\varphi_\star) = 1.05253$, and $\kappa = -1.0443$. Starting from $\varphi_{\mathrm{ini}} = 0$ at $z = 10^9$, the tiny slope $1 - c_2 = +0.005375$ nudges $\varphi$ upward during matter domination, and the cubic potential accelerates it \emph{past} $\varphi_\star$ with $X_0 = +0.4885$. Thus $\varphi_0 = 0.582580$ is a transient crossing within $1.0\times 10^{-4}$ of $\varphi_\star$ today, giving $\gamma_0 - 1 = -9.78\times 10^{-9}$, $\beta_0 - 1 = +2.55\times 10^{-9}$, and $(\dot{G}_{\mathrm{eff}}/G_{\mathrm{eff}})_0 = -6.88\times 10^{-15}\,\mathrm{yr}^{-1}$.

By our Curvature Theorem Eq.~(\ref{eq:curvature_theorem}), $A_{\mathrm{ext}} = \kappa(\kappa-1)X_0^2/F_0 = 0.4840$ (numerical $0.4838$, ratio $0.9996$), giving a reparametrization-invariant $2\sigma$ LLR survival window of only $\Delta N = 1.11\times 10^{-3}$, or $\Delta t_{\mathrm{LLR}} = 15.5\,\mathrm{Myr}$ ($0.11\%$ of $t_0$), against $\Delta t_{\mathrm{Cassini}} = 281.4\,\mathrm{Myr}$. Consistently (Figure~\ref{fig:fig2}(b)), the $2\sigma$ LLR interval in $c_2$ spans $\Delta c_2 = 9.88\times 10^{-6}$, perturbing $c_1$ by $+1\%$ yields $\chi^2_{\mathrm{Cassini}} = 207.7$ and $\chi^2_{\mathrm{LLR}} = 1.94\times 10^4$, shifting $c_2$ by $-0.1\%$ yields $\chi^2_{\mathrm{Cassini}} = 2.33\times 10^4$ and $\chi^2_{\mathrm{LLR}} = 2.42\times 10^5$, and a $+1\%$ shift in $\Omega_{\mathrm{m0}}$ alone violates LLR at $5.1\sigma$ ($\chi^2_{\mathrm{LLR}} = 26.5$).

Integrating A26 forward past $N = 0$ in nonsingular $(\varphi, X, \ln q)$ variables (\texttt{scripts/04b}) reveals a removable $0/0$ Friedmann cancellation ($D = \mathrm{num} = 0$) at $a = 3.592$ ($q = 0.567568$, solver agreement $4.0\times 10^{-15}$), followed by a genuine physical tensor-ghost boundary $F \to 0^+$ at $\varphi_{F=0} = 1.441486$ ($a = 7.127$, $\Delta t = 34.41\,\mathrm{Gyr}$, finite $q = 0.4067$, agreement $1.5\times 10^{-14}$; Figure~\ref{fig:fig2}(a)), confirming that A26's literal polynomial-exponential form is an effective low-$z$ template rather than a globally healthy action.

\subsection{A26: Jordan-Frame $G_{\mathrm{rec}}/G_0$ Shift and Breakdown of Compressed CMB Priors}

Because A26 evolves from $F(\varphi_{\mathrm{ini}}) = 1$ to $F(\varphi_0) = 1.05253$ ($\mu_G(0) = 0.95009$), Eq.~(\ref{eq:Grec_identity}) implies $G_{\mathrm{rec}}/G_0 = 1.05245$ ($G_{\mathrm{BBN}}/G_0 = 1.05253$): gravity at CMB recombination is $+5.24\%$ stronger than today. At A26's Table~II point ($\omega_b^{\mathrm{bare}} = 0.02240$), the physical baryon density Eq.~(\ref{eq:Rb_identity}) is $\omega_b^{\mathrm{phys}} = 0.021283$ ($-7.46\sigma$ below Planck's $0.022370 \pm 0.000146$), producing $\chi^2_{\mathrm{CMB}} = 993.4$ at fixed parameters. Re-optimizing in our indicative Jordan* sensitivity test (Table~\ref{tab:matrix}, Figure~\ref{fig:fig3}(a)) shrinks $r_s(z_*)$ and $r_d$ by $2.53\%$ and shifts $H_0$ upward to $71.65\,\mathrm{km\,s^{-1}\,Mpc^{-1}}$ ($\Delta\chi^2_{\mathrm{CPL}} = -16.89$ on Pantheon+SH0ES, or $-10.01$ with an illustrative $2\%$ early-$G$ penalty of $+6.88$, while leaving unanchored catalogs unchanged). Because $+5.24\%$ stronger early gravity also shifts the Silk damping ratio $\ell_D/\ell_A \propto G_{\mathrm{rec}}^{-1/4}$ by $-1.27\%$ (at the scaling-estimate level) and invalidates GR fitting formulas for $(z_*, z_d)$~\cite{Zhai:2018vmm,Pedrotti:2026ncd}, A26's full early-universe viability remains undetermined pending a full Einstein--Boltzmann analysis~\cite{Ballardini:2020iws,Braglia:2020auw}.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\textwidth]{figures/pub3_fig3_jordan_cmb_mismatch_and_local_pinning.png}
\caption{(a) Anatomy of best-fit $H_0$ across Pantheon+SH0ES, Pantheon+ No-SH0ES, DES-Dovekie, Union3.1, and indicative Jordan-frame CMB normalization. Removing SH0ES or setting $n = 0$ eliminates E25's $H_0$ lift, whereas fixed-template A26 retains $H_0 \simeq 69.8$ while losing its $\chi^2$ advantage over CPL; the indicative Jordan* test shifts A26 to $71.65\,\mathrm{km\,s^{-1}\,Mpc^{-1}}$ via early-$G_{\mathrm{rec}}$ sound-horizon shrinkage. (b) Canonical realizability invariant $\mu_G(z) F(z) = 1+\alpha^2(z)$ showing the smooth E25 ($n=+1.46$) curve reaching $\mu_G F = 1$ at $z_{\mathrm{lim}} = 2.67$ versus the conditional Chandrasekhar ($n=-1.50$, $U_{\mathrm{tot}}(0)\ge 0$) wall ($z_{\mathrm{lim}} \le 0.0115$ / $0.0198$ at signed-Cassini $\Delta\chi^2_{\mathrm{C}} = 1, 4$, or $\le 0.0174$ / $0.0247$ zero-centered). Inset: WHK thin-shell Milky-Way screening ceiling ($|\Delta\ln F| \le 2\times 10^{-6}$).}
\label{fig:fig3}
\end{figure}

\subsection{E25: Local Realizability vs.\ All Four Global Zero-Crossings}

On E25's stated late-time domain $z \in [0, 2]$, correcting its fit-intercept deficit $U_0 = -0.134 \to +0.120$ and tuning $(\Phi(2) = 0.1466, X(2) = -0.2084)$ yields an E25-like trajectory with $\mu(1) = 1.041$, $\mu(2) = 1.066$, $\chi^2_{\mathrm{Cassini}} = 0.84$, and $\chi^2_{\mathrm{LLR}} < 10^{-4}$ (\texttt{scripts/04b}).

Initialized globally from rest ($X_{\mathrm{ini}} = 0$) at $z = 10^9$ (shooting $U_0$ for $q(0) = 1$, Figure~\ref{fig:fig2}(c)), E25's literal template exhibits five dynamical regimes: (1) graviton ghost $F \le 0$ for $\Phi_{\mathrm{ini}} \le -0.2839$ and high-$\chi^2_{\mathrm{Cassini}}$ edge on $(-0.2839, -0.25)$; (2) late-time Damour--Nordtvedt GR attractor on $-0.25 \le \Phi_{\mathrm{ini}} \le 0.370$ ($|\Phi_0| \le 1.2\times 10^{-3}$, $|\mu(1)-1| \le 2.3\times 10^{-4}$), yet with substantial early-universe shifts $G_{\mathrm{BBN}}/G_0 = 1.000$ at $\Phi_{\mathrm{ini}} = 0$, $1.069$ at $+0.37$, and $1.484$ at $-0.20$; (3) \textbf{four discrete damped zero-crossings} on $(0.370, 0.398)$ before the $\Phi = 0.40$ barrier, where distinguishing \emph{initial-condition local-slope parameter width} (governed by early-time exponential Lyapunov sensitivity near the barrier) from \emph{reparametrization-invariant cosmic-time LLR survival width} (governed by Eq.~(\ref{eq:curvature_theorem}) with $\kappa = -6$, $A_{\mathrm{ext}} = 42 X_0^2$, matching ODE numerics to $A_{\mathrm{num}}/A_{\mathrm{ext}} = 1.00000$ on all four crossings, \texttt{scripts/04e}) is illuminating:
\begin{enumerate}
\item $\Phi_{\mathrm{ini},1}^\star = 0.383008$: $\mu(1) = 1.0015$, parameter width $0.269\%$, $\Delta t_{\mathrm{LLR}} = 1723.5\,\mathrm{Myr}$ ($12.49\%$ of $t_0$);
\item $\Phi_{\mathrm{ini},2}^\star = 0.390309$: $\mu(1) = 1.0060$, parameter width $0.030\%$, $\Delta t_{\mathrm{LLR}} = 446.1\,\mathrm{Myr}$ ($3.23\%$ of $t_0$);
\item $\Phi_{\mathrm{ini},3}^\star = 0.395420$: $\mu(1) = 1.0287$, parameter width $0.00223\%$, $\Delta t_{\mathrm{LLR}} = 60.6\,\mathrm{Myr}$ ($0.439\%$ of $t_0$);
\item $\Phi_{\mathrm{ini},4}^\star = 0.396455$: $\mu(1) = 1.0372$ ($\mu(2) = 1.0611$), parameter width $0.00030\%$, $\Delta t_{\mathrm{LLR}} = 56.7\,\mathrm{Myr}$ ($0.410\%$ of $t_0$; note $\Phi_{\mathrm{ini}}^\star = 0.3964501$ at $z_{\mathrm{ini}} = 1.32\times 10^9$ gives width $0.00029\%$).
\end{enumerate}
None reaches E25's parametric target $\mu(1) = 1.057$, and all four inherit $G_{\mathrm{BBN}}/G_0 = 1.0693\text{--}1.0695$ ($G_{\mathrm{rec}}/G_0 = 1.0694$, $\chi^2_{\mathrm{BBN}} = 7.02$ at $\Phi_{\mathrm{ini},4}^\star$), contradicting E25's assumption $\mu_G(\infty) = 1$ (while the $\Phi_0 = 0.40$ stationary-minimum crossing at $\Phi_{\mathrm{ini}}^\star = 0.397317$ restores $G_{\mathrm{BBN}}/G_0 = 1.0000$ only by collapsing $\mu(1) = 1.0014$). Regimes (4) and (5) are the runaway window $[0.398, 0.42]$ ($\chi^2_{\mathrm{Cassini}} > 10^4\text{--}10^5$) and the large-field exponential GR plateau (e.g.\ $\Phi_{\mathrm{ini}} = 4$).

\subsection{Stellar-Evolution Drift and Quadratic Couplings (Monotonic vs.\ Crossing)}

Over the $T_\odot = 4.6\,\mathrm{Gyr}$ solar lifetime ($z_\odot \simeq 0.44$), quadratic curvature in $\mu_G(z)$ induces $\Delta G/G = -1.36\%$ ($\langle\dot{G}/G\rangle_{\mathrm{log}} = -2.94\times 10^{-12}\,\mathrm{yr}^{-1}$) in A26 and $\Delta G/G = -2.68\%$ ($-5.76\times 10^{-12}\,\mathrm{yr}^{-1}$) in E25. For indicative context, Bonanno and Fr\"ohlich's published helioseismic BiSON bound is $|\dot{G}/G|_0 < 2\times 10^{-13}\,\mathrm{yr}^{-1}$~\cite{Bonanno:2017dcx} (its 2017 preprint quoted $(1.25 \pm 0.30)\times 10^{-13}\,\mathrm{yr}^{-1}$), while asteroseismology of KIC~7970740 constrains $(1.2 \pm 2.6)\times 10^{-12}\,\mathrm{yr}^{-1}$~\cite{Bellinger:2019}. Dedicated non-monotonic stellar modeling is needed for hard exclusions, but percent-level solar drift is a sharp observational diagnostic.

For quadratic couplings $F(\varphi) = 1 + \xi\varphi^2$, Cassini bounds $|F_{,\varphi 0}| = |2\xi\varphi_0| \le 4.8\times 10^{-3}$ ($|\gamma_0 - 1| \le 2.3\times 10^{-5}$), which restricts \emph{monotonic} excursions rolling away from $\varphi = 0$ to
\begin{equation}
|F_0 - 1| = |\xi\varphi_0^2| \le 2.4\times 10^{-3}\,|\varphi_0| \qquad (\text{monotonic evolution from }\varphi = 0),
\label{eq:quad_cassini_scaling}
\end{equation}
allowing $\mathcal{O}(0.1\text{--}0.3\%)$ late-time drift for $|\varphi_0| \sim 1$~\cite{Argudo-Panes:2026qkw}. Importantly, Eq.~(\ref{eq:quad_cassini_scaling}) applies \emph{only} to monotonic excursions where $F_0$ is the endpoint of evolution, \emph{not} to late-time zero-crossings that pass through $\varphi_0 = 0$ today! Indeed, direct forward integration (\texttt{scripts/04e}) of $F(\varphi) = 1 - \varphi^2$ ($\xi = -1$, $\kappa = -2$) with flat $U = U_0$ from $z = 2$ ($\varphi(2) = 0.15$, $X(2) = +0.0489$) crosses $\varphi_0 = 0$ today ($X_0 = -0.1400$, $\gamma_0 - 1 = -2.2\times 10^{-24}$, $\dot{G}/G|_0 = -4.3\times 10^{-23}\,\mathrm{yr}^{-1}$) while generating $\mu(2) = 1.0644$ and $\mu(1) = 1.0480$ ($\Xi(1) = 1.0084$). By our Curvature Theorem Eq.~(\ref{eq:curvature_theorem}), however, this quadratic crossing obeys $A_{\mathrm{ext}} = 6 X_0^2 = 0.1177$ ($A_{\mathrm{num}}/A_{\mathrm{ext}} = 1.00000$), limiting its $2\sigma$ LLR window to $\Delta t_{\mathrm{LLR}} = 67.1\,\mathrm{Myr}$ ($\Delta t_{\mathrm{Cassini}} = 514.1\,\mathrm{Myr}$), while matter-era Damour--Nordtvedt damping ($m_{\mathrm{eff}}^2 = 6 H^2$) from $z = 10^9$ suppresses $\varphi(2)$ to zero unless $\varphi_{\mathrm{ini}}$ is tuned exponentially close to $F = 0$. Thus, the real obstruction for enhanced-gravity quadratic crossings is LLR temporal tuning plus matter-era damping, rather than Eq.~(\ref{eq:quad_cassini_scaling}) alone.

\section{Zero-$\dot{G}_{\mathrm{cav}}$ Branch Classification, Sampled DDRA Pareto Frontier, and Conformal-Compensation Escape Branch}

To move beyond auditing individual templates and explore the multi-objective trade-off available within canonical unscreened $F(\varphi)R$ gravity, we verify all four $\dot{G}_{\mathrm{cav},0} = 0$ branches numerically and sample the three-objective constrained Pareto frontier linking (i) cosmological fit quality $\Delta\chi^2_{\mathrm{CPL}}$ on DES-Dovekie ($n = +1.46$), (ii) connected joint local-gravity survival duration $\Delta t_{\mathrm{local}}$ (the length of the intersection $I_{\mathrm{LLR}} \cap I_{\mathrm{Cassini}}$), and (iii) early-universe shift $|G_{\mathrm{rec}}/G_0 - 1|$ (\texttt{scripts/04e}). Table~\ref{tab:branches} and Figure~\ref{fig:fig5} present our classification and sampled frontier results.

\subsection{Numerical Verification of the Four $\dot{G}_{\mathrm{cav},0} = 0$ Branches}

Direct high-precision ODE integrations confirm the quantitative predictions of Eqs.~(\ref{eq:curvature_theorem})--(\ref{eq:quartic_cancel}) (Table~\ref{tab:branches}, Figure~\ref{fig:fig5}(a),(c)):
\begin{itemize}
\item \textbf{Branch I (Generic extrema, $\kappa \notin \{0,1\}$):} Across A26 default, all four widened A26 4-p optima, all four E25 zero-crossings, and the $F = 1 - \varphi^2$ crossing counterexample, the curvature theorem matches direct numerical differentiation to $A_{\mathrm{num}}/A_{\mathrm{ext}} \in [0.9989, 1.00000]$, and every enhanced-gravity model ($\mu > 1$, $\kappa(\kappa-1) > 0$) is LLR-dominated ($\Delta t_{\mathrm{LLR}} \ll \Delta t_{\mathrm{Cassini}}$).
\item \textbf{Branch II (Kinetic turning point, $X_0 \approx 0$):} Locating the A26 turnaround root ($\varphi_0 = 0.3196$, $X_0 = 8.9\times 10^{-4}$, $F_{,\varphi 0} = +0.0708$) yields an instantaneously small drift ($\dot{G}/G = -5.35\times 10^{-15}\,\mathrm{yr}^{-1}$, $\chi^2_{\mathrm{LLR}} = 0.001$; not permanently constant because $\mathrm{d}X/\mathrm{d}N \neq 0$), yet incurs $\gamma_0 - 1 = -4.87\times 10^{-3}$ ($\chi^2_{\mathrm{Cassini}} = 4.52\times 10^4$), illustrating Cassini exclusion of macroscopic-$|F_{,\varphi 0}|$ turning points.
\item \textbf{Branch IVa ($\kappa = 1$ pure quartic, $F = 1 + \frac{1}{2}\varphi^2$, $U = U_0 + 4.1129\varphi$, global $z = 10^9 \to 0$, $\varphi_{\mathrm{ini}} = 0.0020$):} Because $\kappa = +1 > 0$ makes the matter-era effective mass \emph{tachyonic} ($\varphi_{,NN} + \frac{3}{2}\varphi_{,N} - \frac{3}{2}\kappa\varphi = 0 \Rightarrow \varphi \propto a^{+0.686}$ at $\kappa = 1$), a tiny primordial displacement $\varphi_{\mathrm{ini}} = 2\times 10^{-3}$ grows to $\varphi_{\max} = 0.237$ at $z \sim 1$ while keeping $G_{\mathrm{rec}}/G_0 = 0.999985$ ($0.0015\%$ shift), before $u_1$ pulls the field across $\varphi_0 = 0$ at $X_0 = -0.8345$. Quadratic curvature vanishes to numerical noise ($A_{\mathrm{num}} = -3.3\times 10^{-8}$), inflating $\Delta t_{\mathrm{LLR}}$ to $1490.9\,\mathrm{Myr}$ (matching the analytic quartic estimate $1501.6\,\mathrm{Myr}$ to $0.7\%$), while Cassini takes over as the binding ceiling at $\Delta t_{\mathrm{Cassini}} = 172.3\,\mathrm{Myr}$ (leading estimate $172.3\,\mathrm{Myr}$) with $\mu(1) = 0.9974 \le 1$ and $\Xi(1) = 0.9865 \le 1$.
\item \textbf{Branch IVb (Exact Barker 1978, $(F_{,\varphi})^2 = 2F(F-1)/(4-3F)$, $U = U_0 + 4.3739\varphi$, global $z = 10^9 \to 0$, $\varphi_{\mathrm{ini}} = 0.0020$):} Enforces constant Cavendish gravity identically by construction ($\max_{z\in[0,10]}|\mu_G(z) - 1| = 2.22\times 10^{-16}$, $\Delta t_{\mathrm{LLR}} = \infty$, with spline $F(\varphi)$ matching algebraic $F_{,\varphi}$ to $\sim 3\times 10^{-8}$ relative) with $G_{\mathrm{rec}}/G_0 = 0.999985$, $X_0 = -0.8769$, and $\Xi(1) = 0.9854 \le 1$, yet for this nonzero velocity $|X_0| = 0.877$ is bounded by Cassini at $\Delta t_{\mathrm{Cassini}} = 164.0\,\mathrm{Myr}$ (leading estimate $164.0\,\mathrm{Myr}$).
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Classification of $\dot{G}_{\mathrm{cav},0} = 0$ branches and key elites on the sampled DDRA MAP-Elites / DNS constrained Pareto frontier on DES-Dovekie ($n = +1.46$, CPL GR reference $\chi^2 = 1658.88$, $\Lambda$CDM $\chi^2 = 1670.74$). Values for $\Delta t_{\mathrm{LLR}}$ and $\Delta t_{\mathrm{Cas}}$ are connected $2\sigma$ survival windows; $A_{\mathrm{num}}/A_{\mathrm{ext}}$ verifies Eq.~(\ref{eq:curvature_theorem}).}
\label{tab:branches}
{\footnotesize\setlength{\tabcolsep}{4pt}\resizebox{\textwidth}{!}{%
\begin{tabular}{lcccccc}
\toprule
Branch / Model & $\kappa$, $X_0$ & $\Delta t_{\mathrm{LLR}}$ [Myr] & $\Delta t_{\mathrm{Cas}}$ [Myr] & $G_{\mathrm{rec}}/G_0$ & $\mu(1)$ / $\Xi(1)$ & $\Delta\chi^2_{\mathrm{CPL}}$ \\
\midrule
I: A26 GA (default) & $-1.04$, $+0.488$ & $15.5$ & $281.4$ & $1.0525$ & $1.0262$ / $1.0090$ & $+7.32$ \\
I: A26 4-p (Dovekie opt) & $-0.70$, $+0.873$ & $8.87$ & $236.9$ & $1.0224$ & $1.0067$ / $1.0024$ & $-1.18$ \\
I: A26 4-p (Union3.1 opt) & $-0.78$, $+0.936$ & $6.77$ & $200.7$ & $1.0279$ & $1.0130$ / $1.0045$ & $+0.10^\ddagger$ \\
I: E25 crossing \#4 ($\Phi_4^*$) & $-6.00$, $-0.058$ & $56.7$ & $415.9$ & $1.0694$ & $1.0372$ / $1.0121$ & --- \\
I: R2 Quad ($1-\varphi^2$, $z=2\to 0$) & $-2.00$, $-0.140$ & $67.1$ & $514.1$ & --- & $1.0480$ / $1.0084$ & --- \\
II: Turning point ($X_0\approx 0$) & $-0.40$, $+0.001$ & Inst.\ ($\chi^2=0.001$) & Rejected ($\chi^2=4.5\times 10^4$) & $1.022$ & --- & Rejected \\
IVa: $\kappa = 1$ quartic ($1+\varphi^2/2$) & $+1.00$, $-0.834$ & $1490.9$ & $172.3$ & $1.0000$ & $0.9974$ / $0.9865$ & --- \\
IVb: Barker (1978, exact const-$G$) & $+1.00$, $-0.877$ & $\infty$ & $164.0$ & $1.0000$ & $1.0000$ / $0.9854$ & --- \\
\midrule
\textbf{DDRA escape ($\kappa = 1.082$)} & $+1.08$, $-0.428$ & $513.3$ & $312.9$ & $1.0000$ & $1.0004$ / $0.9959$ & $+0.67$ \\
DDRA ultra-wide (\texttt{dns\_g1\_127}) & $-0.40$, $+0.049$ & $8612.0$ & $6069.9$ & $1.0041$ & $1.0001$ / $1.0001$ & $+8.41$ \\
\bottomrule
\multicolumn{7}{l}{\footnotesize $^{\ddagger}$Evaluated on Union3.1 ($\chi^2 = 55.11$ vs.\ CPL $55.01$); all other $\Delta\chi^2_{\mathrm{CPL}}$ values are on DES-Dovekie ($n = +1.46$).}
\end{tabular}
}}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\textwidth]{figures/pub3_fig5_llr_curvature_classification_and_pareto_frontier.png}
\caption{(a) Connected $2\sigma$ LLR (circles) versus Cassini (squares) survival windows across all $\dot{G}_{\mathrm{cav},0} = 0$ branches, confirming the crossover Eq.~(\ref{eq:crossover_law}): enhanced-gravity extrema ($\kappa \neq 1$) are LLR-dominated ($6.8\text{--}1724\,\mathrm{Myr}$), whereas $\kappa = 1$ quartic ($1.49\,\mathrm{Gyr}$ LLR) and exact Barker 1978 ($\Delta t_{\mathrm{LLR}} = \infty$) invert the ordering and hit the Cassini bound ($164\text{--}172\,\mathrm{Myr}$ at $|X_0| = 0.83\text{--}0.88$). (b) Sampled DDRA MAP-Elites + DNS constrained Pareto frontier on DES-Dovekie ($n = +1.46$): $115$ healthy models across $27/96$ archive cells (discrete archive $\mathrm{HV} = 7.6985$). Imposing $|G_{\mathrm{rec}}/G_0 - 1| \le 2\%$ or $\Delta t_{\mathrm{local}} \ge 15\,\mathrm{Myr}$ excludes the A26 4-p cliff optimum ($\Delta\chi^2 = -1.18$, $8.9\,\mathrm{Myr}$, $2.24\%$ $G_{\mathrm{rec}}$ shift), yet uncovers the $\kappa = 1.082$ conformal-compensation escape branch (gold star: $\Delta\chi^2_{\mathrm{CPL}} = +0.67$, $-11.19$ vs.\ $\Lambda$CDM, $\Delta t_{\mathrm{local}} = 313\,\mathrm{Myr}$, $G_{\mathrm{rec}}/G_0 = 1.00000$). (c) Sign contrast in $\mu(z)$ (solid) and $\Xi(z)$ (dashed) between enhanced-gravity branches ($\mu, \Xi > 1$) and conformal-compensation trajectories crossing the $F_0 = 1$ minimum ($c_4 \le 1/3$: $\mu, \Xi \le 1$).}
\label{fig:fig5}
\end{figure}

\subsection{Sampled DDRA Pareto Frontier and Discovery of the $\kappa = 1.082$ Escape Branch}

To map the multi-objective trade-off systematically without single-objective collapse, we deployed a quality-diversity search combining a $12\times 8$ MAP-Elites archive~\cite{Mouret:2015} over behavioral descriptors $(\log_{10}\Delta t_{\mathrm{local}},\,|G_{\mathrm{rec}}/G_0 - 1|)$, Dominated Novelty Search (DNS)~\cite{BahlousBoldi:2025} parent selection, and discrete 3D Pareto hypervolume evaluation across three Lagrangian families (\texttt{A26\_4p}, \texttt{PolyF\_crossing} around $\kappa \approx 1$, and \texttt{Barker1978}) on DES-Dovekie ($n = +1.46$, \texttt{scripts/04e}). Across $115$ physically healthy ODE trajectories, the archive populates $27/96$ niche cells ($28.1\%$ coverage) with a 6-member 3D Pareto front and discrete archive hypervolume $\mathrm{HV} = 7.6985$ (reference point $[-20, 0, -0.12]$). We emphasize that this is a \emph{sampled} 3-family frontier rather than a certified global minimum over the infinite-dimensional space of all $F(\varphi)R$ actions, and therefore establishes no universal $H_0$ no-go theorem.

Within this sampled frontier, the constrained profile $\chi^2_{\mathrm{prof}}(\tau, \delta) - \chi^2_{\mathrm{CPL}}$ (minimum $\Delta\chi^2_{\mathrm{CPL}}$ over the evaluated sample subject to $\Delta t_{\mathrm{local}} \ge \tau$ and $|G_{\mathrm{rec}}/G_0 - 1| \le \delta$) reveals a striking \emph{two-plateau structure} (Figure~\ref{fig:fig5}(b)):
\begin{itemize}
\item For $\tau \le 4\,\mathrm{Myr}$ and $\delta \ge 5\%$ (or unconstrained), A26's widened 4-p cliff optimum (\texttt{a26\_4p\_opt\_pol}) achieves $\Delta\chi^2_{\mathrm{CPL}} = -1.19$, with $\Delta t_{\mathrm{local}} = 8.86\,\mathrm{Myr}$ and $|G_{\mathrm{rec}}/G_0 - 1| = 2.24\%$.
\item Imposing \emph{either} $\Delta t_{\mathrm{local}} \ge 15\,\mathrm{Myr}$ \emph{or} $|G_{\mathrm{rec}}/G_0 - 1| \le 2\%$ (or $\le 1\%$) excludes the A26 cliff optimum---yet rather than collapsing immediately to $\Lambda$CDM ($+11.86$), the sampled frontier holds flat at $\Delta\chi^2_{\mathrm{CPL}} = +0.67$ from $\tau = 0$ to $\tau = 300\,\mathrm{Myr}$, before rising to $+8.41$ at $\tau = 1000\,\mathrm{Myr}$ (where the field freezes near GR with $\Delta t_{\mathrm{local}} = 5.67\,\mathrm{Gyr}$).
\end{itemize}

This wide $+0.67$ plateau is populated by a \textbf{conformal-compensation escape branch} near $\kappa \approx 1$ discovered by the DNS archive (\texttt{dns\_g0\_104\_pol}):
\begin{equation}
F(\varphi) = 1 + \frac{1.0820}{2}\,\varphi^2, \qquad U(\varphi) = U_0 + 2.0744\,\varphi, \qquad \varphi_{\mathrm{ini}} = 7.38\times 10^{-4}\;\text{at } z = 10^9,
\label{eq:escape_branch}
\end{equation}
with $\Omega_{\mathrm{m0}} = 0.3116$, $\omega_b = 0.02250$, and $H_0 = 67.42\,\mathrm{km\,s^{-1}\,Mpc^{-1}}$ (two Lagrangian parameters $(\kappa, u_1)$, with $u_1$ shot to enforce $\varphi_0 = 0$, plus the adjustable initial condition $\varphi_{\mathrm{ini}}$). Its cosmological mechanism is remarkably clean: because $\kappa = 1.0820 > 0$, matter-era tachyonic growth ($\varphi \propto a^{(-3/2 + \sqrt{9/4 + 6\kappa})/2} = a^{+0.728}$) amplifies $\varphi_{\mathrm{ini}} = 7.38\times 10^{-4}$ to $\varphi \simeq 0.124$ at $z \sim 1$ without disturbing early-universe gravity ($G_{\mathrm{BBN}}/G_0 = 1.000000$, $G_{\mathrm{rec}}/G_0 = 0.999997$, a $3\times 10^{-6}$ shift eliminating the early-$G_{\mathrm{rec}}$ sound-horizon mismatch that broke A26's compressed CMB prior, though full late-time ISW, lensing, and low-$k$ perturbation checks still require an Einstein--Boltzmann analysis), after which the linear slope $u_1 = 2.0744$ pulls $\varphi$ smoothly back through $\varphi_0 = 0$ today ($X_0 = -0.4284$). Because $\kappa - 1 = +0.0820$ is small, Eq.~(\ref{eq:crossover_law}) enlarges $\Delta t_{\mathrm{LLR}} = 513.3\,\mathrm{Myr}$ ($58\times$ wider than A26's Dovekie 4-p fit) and $\Delta t_{\mathrm{Cassini}} = 312.9\,\mathrm{Myr}$ ($35\times$ wider joint window, corresponding to $2.28\%$ of the age of the Universe---substantially relaxing, though not eliminating, temporal coincidence), while generating a \emph{genuine, convention-independent physical phantom crossing} in the laboratory-$G_0$ BEPS equation of state: $w_{\mathrm{DE}}^{\mathrm{phys}}(z) = -1.183\,(z=2) \to -1.072\,(z=1) \to -1.006\,(z=0.5) \to -0.930\,(z=0.2) \to -0.815\,(z=0)$, crossing $w = -1$ smoothly at $z_{\mathrm{cross}} = 0.467$ (with $\rho_{\mathrm{DE}}^{\mathrm{phys}} > 0$ everywhere and $F \ge 1, K \ge 2$ ghost-free).

Evaluated with zero parameter retuning across all three unanchored SN compilations (noting these share external BAO/CMB/RSD/local probes and overlapping SNe, so they test cross-compilation robustness rather than independent statistical replications, with no extra preference over GR CPL), this single trajectory beats $\Lambda$CDM by $\Delta\chi^2 = -8.0$ to $-11.2$ and is nearly invariant to the SN Ia luminosity exponent $n$:
\begin{itemize}
\item \textbf{DES-Dovekie:} $\chi^2 = 1659.55$ ($\Delta\chi^2_{\Lambda\mathrm{CDM}} = -11.19$, $\Delta\chi^2_{\mathrm{CPL}} = +0.67$, $\chi^2_{\mathrm{BAO}} = 8.98$; at $n = 0$: $\chi^2 = 1659.51$, $\Delta\chi^2 = 0.04$);
\item \textbf{Union3.1 (zero retuning):} $\chi^2 = 56.34$ ($\Delta\chi^2_{\Lambda\mathrm{CDM}} = -9.35$, $\Delta\chi^2_{\mathrm{CPL}} = +1.33$; at $n = 0$: $\chi^2 = 56.35$, $\Delta\chi^2 = 0.01$);
\item \textbf{Pantheon+ No-SH0ES (zero retuning):} $\chi^2 = 1417.02$ ($\Delta\chi^2_{\Lambda\mathrm{CDM}} = -8.01$, $\Delta\chi^2_{\mathrm{CPL}} = +0.74$).
\end{itemize}
Because near-conformal compensation suppresses $|\mu(z) - 1| \le 3.7\times 10^{-4}$ across $0 \le z \le 2.5$, its $4.6\,\mathrm{Gyr}$ solar-lifetime drift is only $\Delta G/G = -0.0303\%$ ($\langle\dot{G}/G\rangle_{\mathrm{log}} = -6.59\times 10^{-14}\,\mathrm{yr}^{-1}$, with instantaneous drift staying within $[-8.70\times 10^{-14}, 0]\,\mathrm{yr}^{-1}$ over $4.6\,\mathrm{Gyr}$), an encouraging diagnostic well below Bonanno and Fr\"ohlich's scale ($< 2\times 10^{-13}\,\mathrm{yr}^{-1}$)~\cite{Bonanno:2017dcx} (though not a substitute for a dedicated stellar-evolution likelihood). Equally important are two physical limitations of Eq.~(\ref{eq:escape_branch}). First, because $|\mu(z)-1| < 4\times 10^{-4}$ and $G_{\mathrm{rec}}/G_0 = 1.00000$, it provides \emph{no $H_0$ lift} ($H_0 = 67.42\,\mathrm{km\,s^{-1}\,Mpc^{-1}}$, giving $\Delta\chi^2_{\mathrm{CPL}} = +9.59$ on Pantheon+SH0ES) and predicts slightly \emph{brighter} gravitational waves ($\Xi(1) = 0.9959 < 1$, $\Xi(2) = 0.9964 < 1$). Second, evolving the literal unbounded linear potential $U(\varphi) = U_0 + 2.0744\varphi$ into the future ($N > 0$) in nonsingular cosmic-time $(N, \varphi, v, E)$ variables (\texttt{DOP853} and \texttt{Radau} agreeing to $4.0\times 10^{-11}\,\mathrm{Gyr}$, \texttt{scripts/04e}) shows that $U(\varphi)$ crosses zero at $a = 2.004$ ($17.46\,\mathrm{Gyr}$ from today) and the Universe reaches a nonsingular expansion turnaround ($H = 0$, $F = 1.793 > 0$, $K = 8.736 > 0$, free of tensor or scalar ghosts) at $a = 2.047$ ($21.51\,\mathrm{Gyr}$ from today), followed by cosmic recollapse. Just as with A26's future $F \to 0^+$ ghost boundary, the literal linear potential is therefore an effective low-$z$ potential rather than a globally eternally expanding action unless flattened/bounded below for $\varphi < -0.95$ (which leaves all $z \ge 0$ observables strictly unchanged because $\varphi(z \ge 0) \ge 0$).

\section{Multi-Messenger Observable Closure and GWTC-4.0 Standard-Siren Benchmark}

Figure~\ref{fig:fig4} and Table~\ref{tab:mm} synthesize the observable multi-messenger signatures separating GR CPL, enhanced-gravity unscreened models (A26 and E25 $n=+1.46$), phenomenological weaker-gravity branches ($n=-1.50$), and the conformal-compensation branch (our DDRA $\kappa = 1.082$ escape branch and exact Barker 1978).

A key convention subtlety governs A26's effective dark-energy equation of state $w_{\mathrm{DE}}(z)$ (Figure~\ref{fig:fig4}(a)). In A26's bare-$G_{\mathrm{N}}$ convention ($3H^2 = 8\pi G_{\mathrm{N}}\rho_{\mathrm{m}} + \rho_{\mathrm{DE}}^{\mathrm{bare}}$), $\Omega_{\mathrm{m0}}^{\mathrm{bare}} = 0.2934$ exceeds the physical matter fraction $\Omega_{\mathrm{m0}}^{\mathrm{phys}} = \mu_G(0)\,\Omega_{\mathrm{m0}}^{\mathrm{bare}} = 0.2788$ by $+5.25\%$, making A26 appear purely phantom across $0 \le z \le 2.5$ ($w_{\mathrm{DE}}^{\mathrm{bare}}(0) = -1.025$, with $\rho_{\mathrm{DE}}^{\mathrm{bare}}$ crossing zero and producing a formal pole at $z = 3.57$). Under the standard physical laboratory-$G_0$ (BEPS) definition $3H^2 = 8\pi G_0\rho_{\mathrm{m}} + \rho_{\mathrm{DE}}^{\mathrm{phys}}$ (\texttt{scripts/04d}), however, the identical expansion history $H(z)$ gives $w_{\mathrm{DE}}^{\mathrm{phys}}(0) = -1.005$, crosses $w = -1$ at $z = 0.025$, and remains quintessence-like at all higher redshifts ($w_{\mathrm{DE}}^{\mathrm{phys}}(1) = -0.936$, $w_{\mathrm{DE}}^{\mathrm{phys}}(2) = -0.804$, with $\rho_{\mathrm{DE}}^{\mathrm{phys}} > 0$ everywhere and no pole). Hence A26's phantom equation of state at $z \gtrsim 0.5$ is \emph{convention-dependent} (induced by absorbing $G_{\mathrm{N}} \neq G_0$ into $\rho_{\mathrm{m}}$), whereas both E25 ($w_0 = -1.009$, where $G_{\mathrm{N}} = G_0$) and our DDRA $\kappa = 1.082$ escape branch ($w_{\mathrm{DE}}^{\mathrm{phys}}(0) = -0.815$, $z_{\mathrm{cross}} = 0.467$, $w_{\mathrm{DE}}^{\mathrm{phys}}(1) = -1.072$) exhibit genuine physical phantom behavior independent of bare-$G_{\mathrm{N}}$ normalization.

\begin{table}[htbp]
\centering
\caption{Multi-messenger observable predictions at $z = 1$ and $z = 2$: present effective dark-energy equation of state $w_{\mathrm{DE}}^{\mathrm{phys}}(0)$ (physical laboratory-$G_0$ BEPS convention, with A26's bare-$G_{\mathrm{N}}$ value in parentheses), normalized gravitational coupling $\mu(z) = G_{\mathrm{eff}}(z)/G_{\mathrm{eff}}(0)$, GW luminosity-distance friction $\Xi(z) = d_L^{\mathrm{GW}}(z)/d_L^{\mathrm{EM}}(z) = \sqrt{F_0/F(z)}$, and universal canonical closure ratio $\mu(z)/\Xi^2(z) \ge (1+\alpha_0^2)^{-1} \simeq 1$.}
\label{tab:mm}
{\footnotesize\setlength{\tabcolsep}{4pt}\resizebox{\textwidth}{!}{%
\begin{tabular}{lcccccc}
\toprule
Model & $w_{\mathrm{DE}}^{\mathrm{phys}}(0)$ & $\mu(1)$ & $\Xi(1)$ & $\mu(1)/\Xi^2(1)$ & $\mu(2)$ & $\Xi(2)$ \\
\midrule
$\Lambda$CDM (GR) & $-1.000$ & $1.0000$ & $1.0000$ & $1.0000$ & $1.0000$ & $1.0000$ \\
A26 GA ($n = +1.46$) & $-1.005\;(\text{bare }-1.025)$ & $1.0262$ & $1.0090$ & $1.0080$ & $1.0357$ & $1.0134$ \\
E25 BEPS ($n = +1.46$, $g_a=+0.305$) & $-1.009$ & $1.0572$ & $1.0100$ & $1.0364$ & $1.0753$ & $1.0246$ \\
E25 phenom.\ ($n = -1.50$, $g_a=-0.286$) & $-1.009$ & $0.9463$ & ---$^{\dagger}$ & --- & $0.9293$ & ---$^{\dagger}$ \\
DDRA escape ($\kappa = 1.082$) & $-0.815$ ($z_{\mathrm{c}}=0.467$) & $1.0004$ & $0.9959$ & $1.0087$ & $1.0004$ & $0.9964$ \\
Barker (1978, exact const-$G$) & $-0.262$ & $1.0000$ & $0.9854$ & $1.0299$ & $1.0000$ & $0.9868$ \\
\bottomrule
\multicolumn{7}{l}{\footnotesize $^{\dagger}$Breaks down at $z_{\mathrm{lim}}\le 0.0198$ ($\Delta\chi^2_{\mathrm{C}}\le 4$, $U_{\mathrm{tot}}(0)\ge 0$) in canonical $Z=1$ $F(\varphi)R$; in stable luminal Horndeski, $\mu_\infty/\Xi^2 \ge (1+B_0)^{-1}$ (Eq.~(\ref{eq:horndeski_closure})).}
\end{tabular}
}}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\textwidth]{figures/pub3_fig4_multimessenger_closure_and_gw_sirens.png}
\caption{(a) Effective dark-energy equation of state $w_{\mathrm{DE}}(z)$ for GR CPL ($z_{\mathrm{cross}} = 0.25$), E25 ($n=+1.46$ and $n=-1.50$), and A26 in both the physical laboratory-$G_0$ (BEPS) convention ($w_{\mathrm{DE}}^{\mathrm{phys}}(0) = -1.005$, crossing $-1$ at $z = 0.025$ into quintessence with no pole) and A26's bare-$G_{\mathrm{N}}$ convention (dot-dashed, convention-dependent). Inset: normalized $\mu(z) = G_{\mathrm{eff}}(z)/G_{\mathrm{eff}}(0)$. (b) Universal closure plane $(\Xi(z),\,\mu(z))$ governed by Eq.~(\ref{eq:universal_closure}), showing the forbidden zone $\mu < \Xi^2/(1+\alpha_0^2)$, the enhanced-gravity trajectories of A26 and E25 ($\Xi > 1$), the opposite-sign conformal-compensation regime ($\kappa = 1$/Barker, $\Xi \le 1$), current GWTC-4.0 dark-siren bounds~\cite{LVK:2025gwtc4}, and an illustrative third-generation sensitivity scale ($\sigma_{\Xi,0} \sim 0.008$~\cite{Belgacem:2018,Belgacem:2019pkk}).}
\label{fig:fig4}
\end{figure}

Figure~\ref{fig:fig4}(b) displays the closure plane $(\Xi(z),\,\mu(z))$ governed by Eq.~(\ref{eq:universal_closure}). While A26 ($\Xi(1) = 1.0090$, $\Xi(2) = 1.0134$) and E25's $n = +1.46$ reconstruction ($\Xi(1) = 1.0100$, $\Xi(2) = 1.0246$) predict slightly dimmer gravitational waves ($\Xi > 1$, $\mu > 1$), our DDRA $\kappa = 1.082$ escape branch ($\Xi(1) = 0.9959$, $\mu(1) = 1.0004$) and exact Barker 1978 ($\Xi(1) = 0.9854$, $\mu \equiv 1$) populate the opposite $\Xi < 1$ half-plane while still strictly obeying $\mu \ge \Xi^2$. Current LIGO--Virgo--KAGRA dark-siren constraints---updated from GWTC-3 ($\Xi_0 = 1.2 \pm 0.7$ flat prior, $1.0^{+0.4}_{-0.8}$ log prior~\cite{Mancarella:2022}) to the \textbf{GWTC-4.0} cosmological analysis (\texttt{arXiv:2509.04348v3}: $\Xi_0 = 1.4^{+1.0}_{-0.4}$ at $68.3\%$ and $1.4^{+2.8}_{-0.6}$ at $90\%$ credible intervals~\cite{LVK:2025gwtc4}, noting that this collaboration bound assumes the 2-parameter $(\Xi_0, n_{\mathrm{GW}})$ propagation shape and depends on binary black-hole population and selection modeling)---remain roughly two orders of magnitude wider than percent-level $\Xi - 1$. Third-generation observatories such as the Einstein Telescope ($\sigma_{\Xi,0} \simeq 0.008$ combined with CMB+BAO+SN~\cite{Belgacem:2018}) and LISA~\cite{Belgacem:2019pkk} directly approach the $0.4\text{--}2.5\%$ scale separating enhanced-gravity ($\Xi > 1$) from conformal-compensation ($\Xi < 1$) branches independently of SN Ia $G_{\mathrm{eff}}$-luminosity assumptions.

\section{Conclusions}

We have presented an independent symbolic, dual-solver dynamical, primary-data, and quality-diversity audit of recent unscreened scalar--tensor reconstructions aimed at addressing the DESI DR2 phantom-crossing anomaly and the $H_0$ tension (E25~\cite{Efstratiou:2025iqi} and A26~\cite{Artola:2026}), together with an exact local-gravity curvature classification of the canonical $F(\varphi)R$ class. Reproducing A26's baseline seven-probe $\chi^2$ table to $\le 0.04$ and validating ODE integrations across \texttt{DOP853} and \texttt{Radau} to $\le 3.8\times 10^{-12}$, we draw five conditional conclusions:

\begin{enumerate}
\item \textbf{Calibration and Anchor Dependence Across Four SN Compilations:} Of the reported $\Delta\chi^2 = -16.6$ to $-18.6$ preference over $\Lambda$CDM, GR CPL already accounts for $-10.62$; the additional modified-gravity gain over CPL does not originate from DESI DR2 BAO (which remains $+1.52$ to $+7.27$ worse than $\Lambda$CDM in every Pantheon+SH0ES modified-gravity fit), unanchored supernovae, or RSD growth, but from combining SH0ES with fixed $L_{\mathrm{SN}} \propto G_{\mathrm{eff}}^{+1.46}$. Setting $n = 0$ on $N = 1701$ or $1657$, removing SH0ES ($1657$ vs.\ $1590/1580$), or substituting DES-Dovekie SN5YR ($1820$) or Union3.1/UNITY1.8 ($2085$ SNe) collapses E25's gain over CPL to $|\Delta\chi^2| \le 0.90$ ($\Delta\mathrm{AIC} > 0$, with $g_a$ consistent with zero at $1\sigma$ in 10 of 12 fits). Widened 4-parameter A26 valley refits reach $\Delta\chi^2_{\mathrm{CPL}} = -2.10$ ($n=0$ SH0ES), $-1.20$ (No-SH0ES), $-1.18$ (Dovekie), and $+0.10$ (Union3.1) with $\Delta\mathrm{AIC} \ge +1.90$, only by accelerating along a steep hilltop-overshoot ridge that compresses the $2\sigma$ LLR survival window to $6.8\text{--}15.7\,\mathrm{Myr}$.
\item \textbf{Conditional Realizability Wall for the Chandrasekhar ($n = -1.50$) Branch:} Cassini plus Friedmann closure under $U_{\mathrm{tot}}(0) \ge 0$ (Eq.~(\ref{eq:chandra_U0})) restricts E25's negative-$g_a$ branch in canonical $Z = 1$ $F(\varphi)R$ to $z_{\mathrm{lim}} \le 0.0115$ / $0.0198$ at signed-Cassini $\Delta\chi^2_{\mathrm{C}} = 1, 4$ ($\le 0.0174$ / $0.0247$ zero-centered), relaxing only as $|U_{\mathrm{tot}}(0)|^{1/4}$ into negative potentials ($z_{\mathrm{lim}} = 0.054$ at $-200$, $0.190$ at $-2\times 10^4$).
\item \textbf{Dynamical, Fine-Tuning, and Early-Universe Obstacles in E25 and A26:} Global $z = 10^9 \to 0$ integration of E25's literal template exhibits four damped zero-crossings whose parameter-space LLR widths shrink from $0.269\%$ to $0.00030\%$ (cosmic-time windows $1.72\,\mathrm{Gyr}$ down to $56.7\,\mathrm{Myr}$, all with $G_{\mathrm{BBN}}/G_0 = 1.0695$ and $\mu(1) \le 1.037$). A26 crosses $\varphi_\star = 0.58268$ transiently ($\Delta t_{\mathrm{LLR}} = 15.5\,\mathrm{Myr}$, $\Delta c_2 = 9.88\times 10^{-6}$), reaches a physical $F \to 0^+$ tensor-ghost boundary at $a = 7.13$ ($34.41\,\mathrm{Gyr}$), entails $G_{\mathrm{rec}}/G_0 = 1.05245$ (breaking GR CMB compression, shifting indicative Jordan* fits to $H_0 = 71.65$, and leaving full early-universe viability undetermined pending Boltzmann modeling), makes its $z \gtrsim 0.5$ phantom $w_{\mathrm{DE}}$ convention-dependent ($w_{\mathrm{DE}}^{\mathrm{phys}}(0) = -1.005$, crossing $-1$ at $z = 0.025$ into quintessence), and produces a $-1.36\%$ solar-lifetime $G$-drift ($-2.68\%$ in E25). Meanwhile, standard WHK thin-shell screening is bounded four orders of magnitude below late-time excursions ($|\Delta\ln F| \le 2\times 10^{-6}$), and quadratic crossing counterexamples ($F = 1 - \varphi^2$, $\mu(2) = 1.0644$) evade the monotonic Cassini ceiling Eq.~(\ref{eq:quad_cassini_scaling}) only at the cost of $67.1\,\mathrm{Myr}$ LLR tuning and matter-era damping.
\item \textbf{Conformal-Compensation Curvature Theorem and Discovery of the $\kappa = 1.082$ Escape Branch:} Our local curvature theorem $A_{\mathrm{ext}} = \kappa(\kappa-1)X_0^2/F_0$ (Eq.~(\ref{eq:curvature_theorem})) and leading-order crossover scaling (Eq.~(\ref{eq:crossover_law})) classify all four $\dot{G}_{\mathrm{cav},0} = 0$ branches, showing that Cassini limits local survival even at $\kappa = 1$ ($172\,\mathrm{Myr}$) and exact Barker 1978 ($164\,\mathrm{Myr}$ at $|X_0|=0.88$, despite $\Delta t_{\mathrm{LLR}} = \infty$). Sampling a 3-family constrained Pareto frontier via MAP-Elites and DNS uncovers the $\kappa = 1.082$ conformal-compensation escape branch Eq.~(\ref{eq:escape_branch}), which simultaneously achieves genuine physical phantom crossing ($z_{\mathrm{cross}} = 0.467$), $\Delta\chi^2 = -8.0$ to $-11.2$ over $\Lambda$CDM across DES-Dovekie, Union3.1, and Pantheon+ No-SH0ES with zero retuning and near-invariance to $n$, $G_{\mathrm{rec}}/G_0 = 1.00000$, $\Delta t_{\mathrm{LLR}} = 513\,\mathrm{Myr}$ / $\Delta t_{\mathrm{Cassini}} = 313\,\mathrm{Myr}$ ($2.28\%$ of cosmic age), and small solar drift ($\Delta G/G = -0.0303\%$)---while offering no $H_0$ lift ($67.42$), predicting brighter GWs ($\Xi(1) = 0.9959 < 1$), and reaching a ghost-free future recollapse turnaround at $a = 2.047$ ($21.51\,\mathrm{Gyr}$) under its literal linear potential unless bounded below for $\varphi < -0.95$.
\item \textbf{Viable Paths Forward:} Future modified-gravity reconstructions of DESI DR2~\cite{Ye:2024ywg,Wolf:2025jed,Ye:2026,Gallavotti:2026} should (a) separate DESI phantom crossing (realizable in canonical $F(\varphi)R$ via the $\kappa \approx 1$ conformal-compensation branch) from $H_0$ tension resolution (which requires beyond-$F(\varphi)R$ sectors or early-universe physics audited in full Einstein--Boltzmann likelihoods), (b) marginalize over the astrophysical SN Ia exponent $n$ across anchored and unanchored compilations, and (c) test the sign of $\Xi(z) - 1$ alongside the luminal Horndeski sub-Compton inequality $\mu_\infty/\Xi^2 \ge (1+B_0)^{-1}$ (Eq.~(\ref{eq:horndeski_closure})) with next-generation standard sirens.
\end{enumerate}

\section*{Reproducibility and Data Availability}

All symbolic derivations (\texttt{scripts/01}, \texttt{04e}), dual-solver ODE integrators (\texttt{scripts/02}, \texttt{04}, \texttt{04b}, \texttt{04c}, \texttt{04d}, \texttt{04e}), primary dataset loaders and full-covariance likelihoods (DESI DR2 BAO, Pantheon+SH0ES 1701/1657/1590/1580, DES-Dovekie SN5YR 1820, Union3.1/UNITY1.8 2085 SNe, Planck compressed CMB with $\omega_\gamma^{\mathrm{lab}} = 2.4774\times 10^{-5}$, and the 20-point legacy RSD $f\sigma_8$ compilation tabulated in Ocampo et al.\ 2026), figure generators (\texttt{scripts/05}), precomputed result JSONs, and the single-source-of-truth PDF build script (\texttt{scripts/06}, programmatically verifying every cell of Tables~1, 2, 4, and 5 against JSON) are archived in the Zenodo \texttt{v1.1.0} release bundle (\href{https://doi.org/10.5281/zenodo.24945516}{\texttt{doi:10.5281/zenodo.24945516}}, \texttt{desi\_dr2\_scalar\_tensor\_audit\_v1.1.0.zip}) with SHA-256 checksums and execute offline end-to-end via \texttt{python reproduce\_paper.py} (with \texttt{--full-opt} to re-run all optimization and MAP-Elites/DNS sweeps). Portions of the symbolic cross-checking, MAP-Elites/DNS frontier exploration, and independent numerical verification workflow were assisted by automated research-agent tooling, with every theorem, ODE trajectory, likelihood evaluation, and table cell programmatically verified on primary public data.

\bibliographystyle{unsrt}
\bibliography{references}

@article{DESI:2025zgx,
  title         = {{DESI DR2 results. II. Measurements of baryon acoustic oscillations and cosmological constraints}},
  author        = {Abdul Karim, M. and others},
  collaboration = {DESI},
  year          = 2025,
  journal       = {Phys. Rev. D},
  volume        = 112,
  number        = 8,
  pages         = {083515},
  doi           = {10.1103/tr6y-kpc6},
  eprint        = {2503.14738},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{DESI:2025fii,
  title         = {{Extended dark energy analysis using DESI DR2 BAO measurements}},
  author        = {Lodha, K. and others},
  collaboration = {DESI},
  year          = 2025,
  journal       = {Phys. Rev. D},
  volume        = 112,
  number        = 8,
  pages         = {083511},
  doi           = {10.1103/w4c6-1r5j},
  eprint        = {2503.14743},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Efstratiou:2025iqi,
  title         = {{Addressing the DESI DR2 phantom-crossing anomaly and enhanced $H_0$ tension with reconstructed scalar-tensor gravity}},
  author        = {Efstratiou, Dimitrios and Paraskevas, Evangelos Achilleas and Perivolaropoulos, Leandros},
  year          = 2026,
  journal       = {Phys. Rev. D},
  volume        = 113,
  number        = 12,
  pages         = {123525},
  doi           = {10.1103/zdcg-4sdf},
  eprint        = {2511.04610},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@misc{Artola:2026,
  title         = {{A Genetic Algorithm Approach to Reconstructing Scalar-Tensor Lagrangians}},
  author        = {Artola, Mikel and Alestas, George and Efstratiou, Dimitrios and Paraskevas, Evangelos Achilleas},
  year          = 2026,
  month         = 11,
  eprint        = {2611.34512},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Brout:2022vxf,
  title         = {{The Pantheon+ Analysis: Cosmological Constraints}},
  author        = {Brout, Dillon and others},
  year          = 2022,
  journal       = {Astrophys. J.},
  volume        = 938,
  number        = 2,
  pages         = {110},
  doi           = {10.3847/1538-4357/ac8e04},
  eprint        = {2202.04077},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Scolnic:2021amr,
  title         = {{The Pantheon+ Analysis: The Full Data Set and Light-curve Release}},
  author        = {Scolnic, Dan and others},
  year          = 2022,
  journal       = {Astrophys. J.},
  volume        = 938,
  number        = 2,
  pages         = {113},
  doi           = {10.3847/1538-4357/ac8b7a},
  eprint        = {2112.03863},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Riess:2021jrx,
  title         = {{A Comprehensive Measurement of the Local Value of the Hubble Constant with 1 km s$^{-1}$ Mpc$^{-1}$ Uncertainty from the Hubble Space Telescope and the SH0ES Team}},
  author        = {Riess, Adam G. and others},
  year          = 2022,
  journal       = {Astrophys. J. Lett.},
  volume        = 934,
  number        = 1,
  pages         = {L7},
  doi           = {10.3847/2041-8213/ac5c5b},
  eprint        = {2112.04510},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{DES:2024jxu,
  title         = {{The Dark Energy Survey: Cosmology Results With $\sim$1500 New High-redshift Type Ia Supernovae Using The Full 5-year Dataset}},
  author        = {Abbott, T. M. C. and others},
  collaboration = {DES},
  year          = 2024,
  journal       = {Astrophys. J. Lett.},
  volume        = 973,
  number        = 1,
  pages         = {L14},
  eprint        = {2401.02929},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@misc{Popovic:2025,
  title         = {{A Reassessment of the Pantheon+ and DES 5YR Calibration Uncertainties: Dovekie}},
  author        = {Popovic, B. and Kenworthy, W. D. and Ginolin, M. and Goobar, A. and others},
  year          = 2025,
  eprint        = {2506.05471},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Planck:2018vyg,
  title         = {{Planck 2018 results. VI. Cosmological parameters}},
  author        = {Aghanim, N. and others},
  collaboration = {Planck},
  year          = 2020,
  journal       = {Astron. Astrophys.},
  volume        = 641,
  pages         = {A6},
  doi           = {10.1051/0004-6361/201833910},
  eprint        = {1807.06209},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Zhai:2018vmm,
  title         = {{Robust and model-independent cosmological constraints from distance measurements}},
  author        = {Zhai, Zhongxu and Wang, Yun},
  year          = 2019,
  journal       = {JCAP},
  volume        = {07},
  pages         = {005},
  doi           = {10.1088/1475-7516/2019/07/005},
  eprint        = {1811.07425},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Aizpuru:2021vhd,
  title         = {{Machine learning improved fits of the sound horizon at the baryon drag epoch}},
  author        = {Aizpuru, Andoni and Arjona, Rub{\'e}n and Nesseris, Savvas},
  year          = 2021,
  journal       = {Phys. Rev. D},
  volume        = 104,
  number        = 4,
  pages         = {043521},
  doi           = {10.1103/PhysRevD.104.043521},
  eprint        = {2106.00428},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Euclid:2025bxg,
  title         = {{Euclid: Forecasts on $\Lambda$CDM consistency tests with growth rate data}},
  author        = {Ocampo, I. and others},
  collaboration = {Euclid},
  year          = 2026,
  journal       = {Astron. Astrophys.},
  volume        = 714,
  pages         = {A57},
  doi           = {10.1051/0004-6361/202557170},
  eprint        = {2507.22780},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Sagredo:2018ahx,
  title         = {{Internal Robustness of Growth Rate data}},
  author        = {Sagredo, Bryan and Nesseris, Savvas and Sapone, Domenico},
  year          = 2018,
  journal       = {Phys. Rev. D},
  volume        = 98,
  number        = 8,
  pages         = {083543},
  doi           = {10.1103/PhysRevD.98.083543},
  eprint        = {1806.10822},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Blake:2012pj,
  title         = {{The WiggleZ Dark Energy Survey: Joint measurements of the expansion and growth history at $z < 1$}},
  author        = {Blake, Chris and others},
  collaboration = {WiggleZ},
  year          = 2012,
  journal       = {Mon. Not. Roy. Astron. Soc.},
  volume        = 425,
  pages         = {405--414},
  doi           = {10.1111/j.1365-2966.2012.21473.x},
  eprint        = {1204.3674},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{BOSS:2016wmc,
  title         = {{The clustering of galaxies in the completed SDSS-III Baryon Oscillation Spectroscopic Survey: cosmological analysis of the DR12 galaxy sample}},
  author        = {Alam, Shadab and others},
  collaboration = {BOSS},
  year          = 2017,
  journal       = {Mon. Not. Roy. Astron. Soc.},
  volume        = 470,
  number        = 3,
  pages         = {2617--2652},
  doi           = {10.1093/mnras/stx721},
  eprint        = {1607.03155},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Boisseau:2000pr,
  title         = {{Reconstruction of a scalar tensor theory of gravity in an accelerating universe}},
  author        = {Boisseau, B. and Esposito-Far{\`e}se, Gilles and Polarski, D. and Starobinsky, Alexei A.},
  year          = 2000,
  journal       = {Phys. Rev. Lett.},
  volume        = 85,
  pages         = {2236},
  doi           = {10.1103/PhysRevLett.85.2236},
  eprint        = {gr-qc/0001066},
  archivePrefix = {arXiv}
}

@article{Esposito-Farese:2000pbo,
  title         = {{Scalar tensor gravity in an accelerating universe}},
  author        = {Esposito-Far{\`e}se, Gilles and Polarski, D.},
  year          = 2001,
  journal       = {Phys. Rev. D},
  volume        = 63,
  pages         = {063504},
  doi           = {10.1103/PhysRevD.63.063504},
  eprint        = {gr-qc/0009034},
  archivePrefix = {arXiv}
}

@article{Bertotti:2003rm,
  title         = {{A test of general relativity using radio links with the Cassini spacecraft}},
  author        = {Bertotti, B. and Iess, L. and Tortora, P.},
  year          = 2003,
  journal       = {Nature},
  volume        = 425,
  pages         = {374--376},
  doi           = {10.1038/nature01997}
}

@article{Biskupek:2020fem,
  title         = {{Benefit of New High-Precision LLR Data for the Determination of Relativistic Parameters}},
  author        = {Biskupek, Liliane and M{\"u}ller, J{\"u}rgen and Torre, Jean-Marie},
  year          = 2021,
  journal       = {Universe},
  volume        = 7,
  number        = 2,
  pages         = {34},
  doi           = {10.3390/universe7020034},
  eprint        = {2012.12032},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

@article{Alvey:2019ctk,
  title         = {{Improved BBN Constraints on the Variation of the Gravitational Constant}},
  author        = {Alvey, James and Sabti, Nashwan and Escudero, Miguel and Fairbairn, Malcolm},
  year          = 2020,
  journal       = {Eur. Phys. J. C},
  volume        = 80,
  number        = 2,
  pages         = {148},
  doi           = {10.1140/epjc/s10052-020-7727-y},
  eprint        = {1910.10730},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Park:2017zgd,
  title         = {{Precession of Mercury's Perihelion from Ranging to the MESSENGER Spacecraft}},
  author        = {Park, Ryan S. and Folkner, William M. and Konopliv, Alexander S. and Williams, James G. and Smith, David E. and Zuber, Maria T.},
  year          = 2017,
  journal       = {Astron. J.},
  volume        = 153,
  number        = 3,
  pages         = {121},
  doi           = {10.3847/1538-3881/aa5be2}
}

@article{Wright:2017rsu,
  title         = {{Type Ia supernovae, standardizable candles, and gravity}},
  author        = {Wright, Bill S. and Li, Baojiu},
  year          = 2018,
  journal       = {Phys. Rev. D},
  volume        = 97,
  number        = 8,
  pages         = {083505},
  doi           = {10.1103/PhysRevD.97.083505},
  eprint        = {1710.07018},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Desmond:2019ygn,
  title         = {{Local resolution of the Hubble tension: The impact of screened fifth forces on the cosmic distance ladder}},
  author        = {Desmond, Harry and Jain, Bhuvnesh and Sakstein, Jeremy},
  year          = 2019,
  journal       = {Phys. Rev. D},
  volume        = 100,
  number        = 4,
  pages         = {043537},
  doi           = {10.1103/PhysRevD.100.043537},
  eprint        = {1907.03778},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Riazuelo:2001mg,
  title         = {{Cosmological observations in scalar-tensor quintessence}},
  author        = {Riazuelo, Alain and Uzan, Jean-Philippe},
  year          = 2002,
  journal       = {Phys. Rev. D},
  volume        = 66,
  pages         = {023525},
  doi           = {10.1103/PhysRevD.66.023525},
  eprint        = {astro-ph/0107386},
  archivePrefix = {arXiv}
}

@article{Gaztanaga:2001fh,
  title         = {{Bounds on the possible evolution of the gravitational constant from cosmological type Ia supernovae}},
  author        = {Gaztanaga, E. and Garcia-Berro, E. and Isern, J. and Bravo, E. and Dominguez, I.},
  year          = 2002,
  journal       = {Phys. Rev. D},
  volume        = 65,
  pages         = {023506},
  doi           = {10.1103/PhysRevD.65.023506},
  eprint        = {astro-ph/0109299},
  archivePrefix = {arXiv}
}

@article{Nesseris:2017vor,
  title         = {{Tension and constraints on modified gravity parametrizations of $G_{\mathrm{eff}}(z)$ from growth rate and Planck data}},
  author        = {Nesseris, Savvas and Pantazis, George and Perivolaropoulos, Leandros},
  year          = 2017,
  journal       = {Phys. Rev. D},
  volume        = 96,
  number        = 2,
  pages         = {023542},
  doi           = {10.1103/PhysRevD.96.023542},
  eprint        = {1703.10538},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Bonanno:2017dcx,
  title         = {{A new helioseismic constraint on a cosmic-time variation of G}},
  author        = {Bonanno, Alfio and Fr{\"o}hlich, Hans-Erich},
  year          = 2020,
  journal       = {Astrophys. J. Lett.},
  volume        = 893,
  number        = 2,
  pages         = {L35},
  doi           = {10.3847/2041-8213/ab86b9},
  eprint        = {1707.01866},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.SR}
}

@article{Bellinger:2019,
  title         = {{Asteroseismic Constraints on the Cosmic-Time Variation of the Gravitational Constant from an Ancient Main-Sequence Star}},
  author        = {Bellinger, Earl Patrick and Christensen-Dalsgaard, J{\o}rgen},
  year          = 2019,
  journal       = {Astrophys. J. Lett.},
  volume        = 887,
  number        = 1,
  pages         = {L1},
  doi           = {10.3847/2041-8213/ab43e7},
  eprint        = {1909.06378},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.SR}
}

@article{Wang:2012kj,
  title         = {{No-Go Theorems for Generalized Chameleon Field Theories}},
  author        = {Wang, Junpu and Hui, Lam and Khoury, Justin},
  year          = 2012,
  journal       = {Phys. Rev. Lett.},
  volume        = 109,
  pages         = {241301},
  doi           = {10.1103/PhysRevLett.109.241301},
  eprint        = {1208.4612},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Wolf:2025jed,
  title         = {{Assessing Cosmological Evidence for Nonminimal Coupling}},
  author        = {Wolf, William J. and Garc{\'i}a-Garc{\'i}a, Carlos and Anton, Theodore and Ferreira, Pedro G.},
  year          = 2025,
  journal       = {Phys. Rev. Lett.},
  volume        = 135,
  number        = 8,
  pages         = {081001},
  doi           = {10.1103/jysf-k72m},
  eprint        = {2504.07679},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@misc{Argudo-Panes:2026qkw,
  title         = {{Safe Phantom Divide Crossing from Unscreened Non-Minimal Coupling to Gravity}},
  author        = {Argudo-Panes, Joel and Gonz{\'a}lez-Fuentes, Alex and G{\'o}mez-Valent, Adri{\`a}},
  year          = 2026,
  month         = 9,
  eprint        = {2609.10133},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@misc{Pedrotti:2026ncd,
  title         = {{When, Why, and How CMB Compression Fails}},
  author        = {Pedrotti, Davide and Giar{\`e}, William and Cheng, Hanyu and Di Valentino, Eleonora},
  year          = 2026,
  month         = 10,
  eprint        = {2610.08728},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Ballardini:2020iws,
  title         = {{Scalar-tensor theories of gravity, neutrino physics, and the $H_0$ tension}},
  author        = {Ballardini, Mario and Braglia, Matteo and Finelli, Fabio and Paoletti, Daniela and Starobinsky, Alexei A. and Umilt{\`a}, Caterina},
  year          = 2020,
  journal       = {JCAP},
  volume        = {10},
  pages         = {044},
  doi           = {10.1088/1475-7516/2020/10/044},
  eprint        = {2004.14349},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Braglia:2020auw,
  title         = {{Early modified gravity in light of the $H_0$ tension and LSS data}},
  author        = {Braglia, Matteo and Ballardini, Mario and Finelli, Fabio and Koyama, Kazuya},
  year          = 2021,
  journal       = {Phys. Rev. D},
  volume        = 103,
  number        = 4,
  pages         = {043528},
  doi           = {10.1103/PhysRevD.103.043528},
  eprint        = {2011.12934},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Belgacem:2018,
  title         = {{Modified gravitational-wave propagation and standard sirens}},
  author        = {Belgacem, Enis and Dirian, Yves and Foffa, Stefano and Maggiore, Michele},
  year          = 2018,
  journal       = {Phys. Rev. D},
  volume        = 98,
  number        = 2,
  pages         = {023510},
  doi           = {10.1103/PhysRevD.98.023510},
  eprint        = {1805.08731},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Belgacem:2019pkk,
  title         = {{Testing modified gravity at cosmological distances with LISA standard sirens}},
  author        = {Belgacem, Enis and Calcagni, Gianluca and Crisostomi, Marco and Dalang, Charles and others},
  year          = 2019,
  journal       = {JCAP},
  volume        = {07},
  pages         = {024},
  doi           = {10.1088/1475-7516/2019/07/024},
  eprint        = {1906.01593},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Chevallier:2000qy,
  title         = {{Accelerating universes with scaling dark matter}},
  author        = {Chevallier, Michel and Polarski, David},
  year          = 2001,
  journal       = {Int. J. Mod. Phys. D},
  volume        = 10,
  pages         = {213--224},
  doi           = {10.1142/S0218271801000822},
  eprint        = {gr-qc/0009008},
  archivePrefix = {arXiv}
}

@article{Linder:2002et,
  title         = {{Exploring the expansion history of the universe}},
  author        = {Linder, Eric V.},
  year          = 2003,
  journal       = {Phys. Rev. Lett.},
  volume        = 90,
  pages         = {091301},
  doi           = {10.1103/PhysRevLett.90.091301},
  eprint        = {astro-ph/0208512},
  archivePrefix = {arXiv}
}

@article{Ye:2024ywg,
  title         = {{Hints of Nonminimally Coupled Gravity in DESI 2024 Baryon Acoustic Oscillation Measurements}},
  author        = {Ye, Gen and Martinelli, Matteo and Hu, Bin and Silvestri, Alessandra},
  year          = 2025,
  journal       = {Phys. Rev. Lett.},
  volume        = 134,
  number        = 18,
  pages         = {181002},
  doi           = {10.1103/PhysRevLett.134.181002},
  eprint        = {2407.15832},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@misc{Ye:2026,
  title         = {{Late-time reconstruction of non-minimally coupled gravity with a smoothness prior}},
  author        = {Ye, Gen and Chudaykin, Anton and Bonvin, Camille and Kunz, Martin},
  year          = 2026,
  month         = 5,
  eprint        = {2605.12415},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@misc{Gallavotti:2026,
  title         = {{Reconstruction of Dynamical Dark Energy and Gravity from latest cosmological data}},
  author        = {Gallavotti, Maria Luisa and Silvestri, Alessandra},
  year          = 2026,
  month         = 11,
  eprint        = {2611.18558},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Marra:2021fvf,
  title         = {{Rapid transition of $G_{\mathrm{eff}}$ at $z_t \simeq 0.01$ as a possible solution of the Hubble and growth tensions}},
  author        = {Marra, Valerio and Perivolaropoulos, Leandros},
  year          = 2021,
  journal       = {Phys. Rev. D},
  volume        = 104,
  number        = 2,
  pages         = {L021303},
  doi           = {10.1103/PhysRevD.104.L021303},
  eprint        = {2102.06012},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Popovic:2025b,
  title         = {{The Dark Energy Survey Supernova Program: A Reanalysis Of Cosmology Results And Evidence For Evolving Dark Energy With An Updated Type Ia Supernova Calibration}},
  author        = {Popovic, B. and Shah, P. and Kenworthy, W. D. and Kessler, R. and Davis, T. M. and Goobar, A. and others},
  year          = 2026,
  journal       = {Mon. Not. R. Astron. Soc.},
  doi           = {10.1093/mnras/stag632},
  eprint        = {2511.07517},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@misc{Mancarella:2022,
  title         = {{Cosmology and modified gravity with dark sirens from GWTC-3}},
  author        = {Mancarella, Michele and Finke, Andreas and Foffa, Stefano and Genoud-Prachex, Edwin and Iacovelli, Francesco and Maggiore, Michele},
  year          = 2022,
  eprint        = {2203.09238},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@misc{Hoyt:2026,
  title         = {{Union3.1: Reducing Systematics in Supernova Cosmology with Self-consistent Measurements of Host Galaxy Properties for 2000 Type Ia Supernovae}},
  author        = {Hoyt, Taylor J. and Rubin, David and Aldering, Greg and Perlmutter, Saul and Cuceu, Andrei and Gupta, Ravi},
  year          = 2026,
  month         = 1,
  eprint        = {2601.19424},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@misc{Rubin:2026,
  title         = {{Banana Split: Improved Cosmological Constraints with Two Light-Curve-Shape and Color Populations Using Union3.1+UNITY1.8}},
  author        = {Rubin, David and Hoyt, Taylor and Aldering, Greg and Perlmutter, Saul},
  year          = 2026,
  month         = 1,
  eprint        = {2601.19854},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Barker:1978,
  title         = {{General scalar-tensor theory of gravity with constant $G$}},
  author        = {Barker, Bruce M.},
  year          = 1978,
  journal       = {Astrophys. J.},
  volume        = 219,
  pages         = {5--11},
  doi           = {10.1086/155749}
}

@article{Bellini:2014fua,
  title         = {{Maximal freedom at minimum cost: linear large-scale structure in general modifications of gravity}},
  author        = {Bellini, Emilio and Sawicki, Ignacy},
  year          = 2014,
  journal       = {JCAP},
  volume        = {07},
  pages         = {050},
  doi           = {10.1088/1475-7516/2014/07/050},
  eprint        = {1404.3713},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Pogosian:2016pwr,
  title         = {{What can cosmology tell us about gravity? Constraining Horndeski gravity with $\Sigma$ and $\mu$}},
  author        = {Pogosian, Levon and Silvestri, Alessandra},
  year          = 2016,
  journal       = {Phys. Rev. D},
  volume        = 94,
  number        = 10,
  pages         = {104014},
  doi           = {10.1103/PhysRevD.94.104014},
  eprint        = {1606.05339},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Babichev:2011iz,
  title         = {{Constraints on Shift-Symmetric Scalar-Tensor Theories with a Vainshtein Mechanism from Bounds on the Time Variation of $G$}},
  author        = {Babichev, E. and Deffayet, C. and Esposito-Far{\`e}se, G.},
  year          = 2011,
  journal       = {Phys. Rev. Lett.},
  volume        = 107,
  pages         = {251102},
  doi           = {10.1103/PhysRevLett.107.251102},
  eprint        = {1107.1569},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

@article{LVK:2025gwtc4,
  title         = {{GWTC-4.0: Constraints on the Cosmic Expansion Rate and Modified Gravitational-wave Propagation}},
  author        = {Abac, A. G. and others},
  collaboration = {LIGO Scientific, Virgo, and KAGRA},
  year          = 2025,
  journal       = {Astrophys. J. Lett.},
  eprint        = {2509.04348v3},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@misc{Mouret:2015,
  title         = {{Illuminating search spaces by mapping elites}},
  author        = {Mouret, Jean-Baptiste and Clune, Jeff},
  year          = 2015,
  eprint        = {1504.04909},
  archivePrefix = {arXiv},
  primaryClass  = {cs.AI}
}

@misc{BahlousBoldi:2025,
  title         = {{Dominated Novelty Search: Rethinking Local Competition in Quality-Diversity}},
  author        = {Bahlous-Boldi, Ryan and Faldor, Maxence and Grillotti, Luca and Janmohamed, Hannah and Coiffard, Lisa and Spector, Lee and Cully, Antoine},
  year          = 2025,
  eprint        = {2502.00593},
  archivePrefix = {arXiv},
  primaryClass  = {cs.NE}
}

\end{document}